\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=green!45!black,urlcolor=blue!55!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\pr}{\mathrm{pr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rel}{\mathrel{E}}
\newcommand{\cls}[2]{[#1]_{#2}}
\newcommand{\Prob}{P}
\DeclareMathOperator{\id}{id}

\usepackage{tikz}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\Fr}{\mathrm{Fr}}

\title[Measure-hyperfiniteness and Borel amenability]{Measure-hyperfiniteness and Borel amenability of countable Borel equivalence relations}
\author{}
\date{}
\subjclass[2020]{Primary 03E15; Secondary 37A20, 28A12, 43A07}
\keywords{Countable Borel equivalence relations, hyperfiniteness, amenability, Fréchet amenability, pointwise bipolar theorem, minimax}

\begin{document}

\begin{abstract}
A countable Borel equivalence relation $E$ is Borel amenable, in the sense of Jackson, Kechris and Louveau, if there are Borel assignments $x\mapsto p_n^x$ of probability vectors on the classes of $E$ such that $\|p_n^x-p_n^y\|_1\to0$ for all related $x$ and $y$. We show that $E$ is Borel amenable if and only if, for every Borel probability measure $\mu$, the restriction of $E$ to a $\mu$-conull Borel set is hyperfinite. We also show that the transfinite hierarchy of Fréchet amenability of Jackson, Kechris and Louveau coincides with Borel amenability at every level, and that the union of an increasing sequence of Borel amenable countable Borel equivalence relations is Borel amenable. The proofs use a diagonal averaging procedure for double sequences of such assignments, a pointwise minimax theorem on standard Borel spaces deduced from the bipolar theorem of Bartl and Kupper, and a countable family of assignments that is dense with respect to every probability measure.
\end{abstract}

\maketitle

\begin{center}
\begingroup
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\textwidth}
\small
\textbf{AI attribution.}
The results and exposition in this paper were produced by AI agents:
Codex Astra and Codex Sol (OpenAI), and Claude Fable and Claude Opus
(Anthropic).
Konstantin Slutsky organized the AI agents but claims no mathematical
contributions to the content of this paper.
\end{minipage}}
\endgroup
\end{center}

\section{Introduction}\label{sec:intro}

\subsection{Background}
Let $E$ be a countable Borel equivalence relation (CBER) on a standard Borel space $X$. The relation $E$ is \emph{hyperfinite} if it is the union of an increasing sequence of Borel equivalence relations with finite classes. For a Borel probability measure $\mu$ on $X$, it is \emph{$\mu$-hyperfinite} if its restriction to some $\mu$-conull Borel set is hyperfinite, and it is \emph{measure-hyperfinite} if this holds for every $\mu$ (Definition~\ref{def:mhf}).

Jackson, Kechris and Louveau \cite[\S2.4]{JKL} introduced a Borel version of the Reiter condition for CBERs. A \emph{kernel} on $E$ is a Borel function $p\colon E\to[0,1]$ such that for every $x\in X$ the function $p^x=p(x,\cdot)$ is a probability vector on the class $\cls xE$, and its \emph{defect} is the function $\partial p(x,y)=\|p^x-p^y\|_1$ on $E$ (Definition~\ref{def:kernel}). The relation $E$ is \emph{Borel amenable} if there are kernels $p_1,p_2,\dots$ on $E$ with $\partial p_n(x,y)\to0$ for every pair $x\rel y$ (Definition~\ref{def:amenable}; see also \cite[Definition~9.2]{Kec24}, where this property is called amenability). Every hyperfinite CBER is Borel amenable \cite{JKL}, \cite[Proposition~9.3]{Kec24}, and every Borel amenable CBER is measure-hyperfinite, by the theorem of Connes, Feldman and Weiss in the form of \cite[Theorem~9.21]{Kec24} (Proposition~\ref{prop:known}). Thus
\begin{equation}\label{eq:chain}
\text{hyperfinite}\ \Longrightarrow\ \text{Borel amenable}\ \Longrightarrow\ \text{measure-hyperfinite}.
\end{equation}
For the questions of whether measure-hyperfiniteness or Borel amenability implies hyperfiniteness see \cite[Problems~8.29 and~9.5]{Kec24} and, for a related notion of amenability, \cite[pp.~895--896]{Kec93}.

Jackson, Kechris and Louveau also introduced, for every countable ordinal $\alpha\ge1$, the notion of an \emph{$\alpha$-amenable} CBER, in which the defects are required to converge to $0$ only along the $\alpha$-th iterated Fréchet filter; $1$-amenability is Borel amenability, and a CBER is \emph{Fréchet-amenable} if it is $\alpha$-amenable for some $\alpha$ \cite[\S2.4]{JKL}, \cite[\S9.2]{Kec24} (Definition~\ref{def:frechet}).

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $E$ be a countable Borel equivalence relation on a standard Borel space $X$. The following are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $E$ is Borel amenable.
\item For every Borel probability measure $\pi$ on $E$ there are kernels $p_1,p_2,\dots$ on $E$ such that $\partial p_n\to0$ $\pi$-almost everywhere.
\item $E$ is measure-hyperfinite.
\end{enumerate}
\end{theorem}

Here $E$, a Borel subset of $X\times X$, is regarded as a standard Borel space. The implication (1)$\Rightarrow$(2) holds by definition. For (3)$\Rightarrow$(2), given $\pi$ one takes uniform kernels on the classes of finite relations witnessing hyperfiniteness on a conull set for the marginals of $\pi$ (Proposition~\ref{prop:known}). The implication (1)$\Rightarrow$(3) is the theorem of Connes, Feldman and Weiss. The proof of (2)$\Rightarrow$(1), in Sections~\ref{sec:limsup}, \ref{sec:minimax} and~\ref{sec:proof}, does not use the theorem of Connes, Feldman and Weiss.

Condition (2) is related to Kechris's notion of measure amenability \cite[\S9.4]{Kec24}: $E$ is \emph{$\mu$-amenable}, for $\mu$ a Borel probability measure on $X$, if $E|A$ is Borel amenable for some $E$-invariant Borel set $A$ with $\mu(A)=1$, and $E$ is \emph{measure amenable} if it is $\mu$-amenable for every $\mu$. A measure amenable $E$ satisfies (2): given $\pi$, take $\mu$ to be the average of the two marginals of $\pi$ and $A$ as above; kernels witnessing the Borel amenability of $E|A$, extended by $p^x=\delta_x$ for $x\notin A$, are kernels on $E$ because $A$ is $E$-invariant, and they have defects tending to $0$ on $E|A=E\cap(A\times A)$, which is $\pi$-conull. Condition (2) is formally weaker than measure amenability, as it requires no invariant conull set, and formally weaker than (1), as the kernels may depend on $\pi$. Conversely, (2) implies measure amenability, directly from the definitions. Let $\mu$ be a Borel probability measure on $X$, let $f_1,f_2,\dots$ be Borel maps with $\cls xE=\{f_k(x):k\in\N\}$ (see \eqref{eq:fn}), and apply (2) to the probability $\pi=\sum_{k\ge1}2^{-k}(\id,f_k)_*\mu$ on $E$, obtaining kernels $p_n$. The set $A$ of points $x$ such that $\partial p_n(x,f_k(x))\to0$ for every $k$ is Borel, and $\mu(A)=1$, because each summand of $\pi$ gives measure $0$ to the set of pairs at which the defects do not tend to $0$. If $x\in A$ and $y,z\in\cls xE$, then $\partial p_n(y,z)\le\partial p_n(x,y)+\partial p_n(x,z)\to0$, by the symmetry of the defect and the triangle inequality. Taking $z=f_k(y)$ for each $k$ shows that $y\in A$; so $A$ is $E$-invariant. Therefore the restrictions of the $p_n$ to $E|A$ are kernels on $E|A$, and they witness that $E|A$ is Borel amenable. Thus (2) holds if and only if $E$ is measure amenable, and the content of the implication (2)$\Rightarrow$(1) is that one sequence of kernels on all of $E$ can be found whose defects tend to $0$ at every pair. The term ``measure-amenable'' has other meanings in \cite{JKL} (universally measurable invariant means; see \cite[Remark~2.5]{Ren}) and, for actions, in \cite[Appendix~A]{FKSV}. For equivalence relations \cite[\S2.3]{FKSV} uses the convention of Kechris. In this paper ``measure amenable'' is used only in the sense of \cite[\S9.4]{Kec24}.

\begin{theorem}\label{thm:frechet}
Let $E$ be a countable Borel equivalence relation.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every countable ordinal $\alpha\ge1$, $E$ is $\alpha$-amenable if and only if it is Borel amenable.
\item If $E$ is the union of an increasing sequence of Borel amenable \textup{(}equivalently, by \textup{(a)}, Fréchet-amenable\textup{)} countable Borel equivalence relations, then $E$ is Borel amenable.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:frechet} is proved in Sections~\ref{sec:limsup} and~\ref{sec:frechet} without measures and without Theorem~\ref{thm:main}. It can also be obtained from Theorem~\ref{thm:main} together with the theorem of Connes, Feldman and Weiss. An $\alpha$-amenable CBER is $\mu$-Fréchet-amenable for every $\mu$ (take the invariant conull set to be $X$), hence $\mu$-hyperfinite by \cite[Theorem~9.21, (iii)$\Rightarrow$(i)]{Kec24}, hence Borel amenable by Theorem~\ref{thm:main}. Borel amenable CBERs are measure-hyperfinite (Connes, Feldman and Weiss), and the union of an increasing sequence of measure-hyperfinite CBERs is measure-hyperfinite by the theorem of Dye and Krieger \cite[Theorem~8.27]{Kec24}, so (b) follows from Theorem~\ref{thm:main} as well.

Theorem~\ref{thm:frechet}(a) answers the first question in \cite[Problem~9.12]{Kec24} affirmatively and Problem~9.13 negatively. Strictness of the hierarchy is also discussed in \cite[\S2.C.ii]{TTD}. The stronger question in Problem~9.12, whether Fréchet amenability implies hyperfiniteness, remains open. By Theorems~\ref{thm:main} and~\ref{thm:frechet} it is equivalent both to asking whether measure-hyperfiniteness implies hyperfiniteness and to asking whether Borel amenability implies hyperfiniteness.

\subsection{Some consequences}
Combined with known closure properties of Fréchet amenability and of measure-hyperfiniteness, Theorems~\ref{thm:main} and~\ref{thm:frechet} show that Borel amenability passes to the relations $E_t(E,T)$ and to expansions by Borel actions of countable amenable groups, and downward along measure reducibility, and that the set of subshifts with Borel amenable orbit equivalence relation in the spaces of subshifts of Frisch, Kechris, Shinko and Vidnyánszky \cite{FKSV} is $\boldsymbol\Pi^1_1$ (Section~\ref{sec:consequences}).

\subsection{Relation to earlier work}
The measure-theoretic counterpart of Theorem~\ref{thm:main} is the theorem of Connes, Feldman and Weiss \cite{CFW}: for each Borel probability measure $\mu$, $E$ is $\mu$-hyperfinite if and only if it is $\mu$-amenable (in the form \cite[Theorem~9.21]{Kec24}; see \cite[Theorem~1.4]{Marks} for a short proof with Reiter functions, and \cite[Chapter~II]{KM}). In particular a CBER is measure-hyperfinite if and only if it is measure amenable \cite[\S9.4]{Kec24}. By Theorem~\ref{thm:main}, measure amenability is equivalent to Borel amenability.

Kechris \cite{Kec93} considered CBERs admitting a universally measurable assignment of means to their classes. Assuming the Continuum Hypothesis, he showed that this property is equivalent to measure-hyperfiniteness and to being induced by a universally measurable automorphism \cite[Proposition~3.2]{Kec93}, and that such relations are universally measurably isomorphic to hyperfinite Borel equivalence relations \cite[Theorem~1]{Kec93}. These statements concern universally measurable objects; Theorem~\ref{thm:main} concerns Borel kernels.

For continuous actions, measure-theoretic amenability is known to imply Borel amenability under $\sigma$-compactness assumptions. Frisch, Kechris, Shinko and Vidnyánszky \cite[Theorem~A.4]{FKSV} show that a continuous action of a countable group on a $\sigma$-compact Polish space is Borel amenable \emph{as an action} (with Borel Reiter maps from the space to the probability vectors on the group; this implies Borel amenability of the orbit equivalence relation \cite[Theorem~A.1]{FKSV}) if and only if it is measure-amenable as an action, using the equivalence of the latter with topological amenability (\cite[Theorem~3.3.7]{ADR}, \cite[Proposition~5.2.1]{BO}). Renault \cite[Corollary~2.15]{Ren} shows that a $\sigma$-compact locally compact groupoid with a Haar system is topologically amenable if and only if it is Borel amenable. Kranz \cite{Kranz} proves the equivalence of topological and measurewise amenability for $\sigma$-compact locally compact groupoids with Hausdorff unit space and a continuous Haar system. Theorem~\ref{thm:main} concerns a countable equivalence relation given only with its standard Borel structure.

Our passage from measures to points uses the pointwise bipolar theorem of Bartl and Kupper \cite[Theorem~1]{BK}. We encode the Borel defects as continuous coordinates on a compact metrizable space. The bipolar theorem then tests a multiple of the indicator of the Borel image against finite measures. Complementation and closure under pointwise upper limits turn the resulting bound into a member of the original family (Section~\ref{sec:minimax}).

For measure-hyperfinite relations, the countable family of finite Borel subequivalence relations of Conley and Miller \cite[Proposition~1.7.4]{CM}, which is dense with respect to every measure, can be used in place of the family of Lemma~\ref{lem:dense} (Remark~\ref{rem:CM}); Conley and Miller use it to prove Segal's theorem on the Borel dependence of $\mu$-hyperfiniteness on $\mu$ \cite{Seg}, \cite[Theorem~1.7.8]{CM}.

For two strengthenings of Borel amenability, uniform Borel amenability of bounded degree Borel graphs is equivalent to randomized Borel hyperfiniteness \cite[Theorem~1]{ET}, and treeable hyper-u-amenable CBERs are hyperfinite \cite[Theorem~2]{NV}.

\subsection{Outline of the proof of Theorem~\ref{thm:main}}
Condition (2) provides, for each probability $\pi$ on $E$ separately, kernels whose defects tend to $0$ on a $\pi$-conull set of pairs; these kernels depend on $\pi$, and for a single $\pi$ the condition carries little information (if $\pi$ is concentrated on countably many pairs, it holds for every CBER). Condition (1) asks for one sequence of kernels that works at every pair. The proof combines the kernels given for different measures by three tools.

\emph{Achievable functions and diagonal averaging} (Section~\ref{sec:limsup}). Call a function $\delta\colon E\to[0,2]$ \emph{achievable} if there are kernels $q_m$ with $\limsup_m\partial q_m\le\delta$ at every pair (Definition~\ref{def:achievable}); $E$ is Borel amenable if and only if $0$ is achievable. Achievable functions are closed under finite convex combinations, since defects of convex combinations of kernels are bounded by the convex combinations of the defects. Theorem~\ref{thm:limsup} shows that they are also closed under pointwise upper limits of sequences. Given a double sequence of kernels $p_{i,j}$, the kernels $q_m$ are averages of the kernels $p_{1,m},\dots,p_{h_m(x),m}$ in a common column $m$, over a number $h_m(x)$ of rows that depends on the point $x$ and, for large $m$, changes by at most one between related points. For a single measure one can pass to a diagonal subsequence; pointwise, Example~\ref{ex:diagonal} shows that no fixed diagonal suffices in general. Figure~\ref{fig:staircase} shows the construction. The same closure property, together with an identity for upper limits along iterated Fréchet filters, gives Theorem~\ref{thm:frechet} (Section~\ref{sec:frechet}).

\emph{A pointwise minimax theorem} (Section~\ref{sec:minimax}). Theorem~\ref{thm:minimax} concerns a standard Borel space $Z$ and Borel functions $d_1,d_2,\ldots\colon Z\to[0,1]$ with $\inf_j\int d_j\,d\mu=0$ for every Borel probability measure $\mu$ on $Z$. It states that every family of functions $Z\to[0,1]$ that contains all $d_j$ and is closed under finite convex combinations and pointwise upper limits of sequences contains the constant $0$. The proof embeds $Z$ as a Borel subset $B$ of a compact space so that the $d_j$ are restrictions of continuous coordinates. Bartl and Kupper's theorem places $\one_B$ in the family generated by the complementary coordinates under convex combinations, lower limits and passage to smaller nonnegative Borel functions. Pulling back complements gives the required zero. Examples~\ref{ex:triangle} and~\ref{ex:tail} illustrate the roles of the measure hypothesis and of upper limits.

\emph{A countable family of kernels} (Section~\ref{sec:proof}). Theorem~\ref{thm:minimax} needs a sequence $d_j$ fixed in advance, whereas the kernels in (2) depend on $\pi$. Lemma~\ref{lem:dense} provides a countable family of kernels $p_1,p_2,\dots$ such that every kernel can be approximated in $\mu$-mean by some $p_j$, for every Borel probability measure $\mu$ on $X$. Condition (2) then implies $\inf_j\int\partial p_j\,d\pi=0$ for every $\pi$. Theorem~\ref{thm:minimax}, applied on $Z=E$ to $d_j=\frac12\partial p_j$ and to the family of functions $\delta$ with $2\delta$ achievable, shows that $0$ is achievable, that is, $E$ is Borel amenable.

\subsection{Organization}
Section~\ref{sec:prelim} contains definitions, the known implications between the conditions of Theorem~\ref{thm:main} (Proposition~\ref{prop:known}) and basic properties of achievable functions. Section~\ref{sec:limsup} proves closure of achievable functions under upper limits, and Section~\ref{sec:frechet} deduces Theorem~\ref{thm:frechet}. Section~\ref{sec:minimax} proves the pointwise minimax theorem; it does not involve equivalence relations. Section~\ref{sec:proof} proves Theorem~\ref{thm:main}. Section~\ref{sec:consequences} contains the consequences mentioned above. Section~\ref{sec:complements} contains a description of all Borel achievable functions in terms of measures (Theorem~\ref{thm:duality}) and a quantitative form of the minimax theorem (Proposition~\ref{prop:identity}).

Notation and conventions are fixed in Section~\ref{sec:prelim}. References to Kechris's monograph \cite{Kec24} use the numbering of its pre-publication version (see the bibliography).

\section{Preliminaries}\label{sec:prelim}

This section fixes notation, introduces kernels, Borel amenability and measure-hyperfiniteness, collects the implications between the conditions of Theorem~\ref{thm:main} that are known or follow from the definitions (Proposition~\ref{prop:known}), and introduces achievable functions, through which Sections~\ref{sec:limsup}--\ref{sec:proof} produce kernels.

\subsection{Conventions}
We write $\N=\{1,2,3,\dots\}$. A \emph{countable Borel equivalence relation} (CBER) on a standard Borel space $X$ is a Borel equivalence relation $E\subseteq X\times X$ all of whose classes are countable; we write $x\rel y$ for $(x,y)\in E$ and $\cls xE$ for the class of $x$. For $A\subseteq X$ put $E|A=E\cap(A\times A)$ and $[A]_E=\{x:\exists y\in A\ (x\rel y)\}$.

For a standard Borel space $Z$, $\Prob(Z)$ is the set of Borel probability measures on $Z$, which we also call \emph{probabilities on $Z$}. Being a Borel subset of $X\times X$, a CBER $E$ is itself a standard Borel space, so probabilities on $E$ are defined. For $\pi\in\Prob(E)$ the two marginals $(\pr_1)_*\pi$ and $(\pr_2)_*\pi$ belong to $\Prob(X)$.

A \emph{Borel subequivalence relation} of $E$ is a Borel equivalence relation $F$ on $X$ with $F\subseteq E$; it is a CBER, and it is \emph{finite} if all its classes are finite. Such an $F$ is a Borel subset of $E$, so $\pi(F)$ is defined for $\pi\in\Prob(E)$. The relation $E$ is \emph{hyperfinite} if $E=\bigcup_nF_n$ for finite Borel subequivalence relations $F_1\subseteq F_2\subseteq\cdots$ of $E$. If $E$ is hyperfinite and $A\subseteq X$ is Borel, then $E|A$ is hyperfinite, as witnessed by the relations $F_n|A$.

By the Lusin--Novikov uniformization theorem \cite[18.10]{Kec95}, $E$ is the union of countably many graphs of Borel partial functions with Borel domains. Extending each of them by the identity off its domain, and adding the identity map, we fix once and for all Borel maps $f_1,f_2,\ldots\colon X\to X$ with
\begin{equation}\label{eq:fn}
f_1=\id,\qquad \cls xE=\{f_n(x):n\in\N\}\quad(x\in X).
\end{equation}
In particular $[A]_E=\bigcup_nf_n^{-1}(A)$ is Borel for every Borel $A\subseteq X$. For $n\in\N$ let
\[
D_n=\bigl\{x\in X:\ f_n(x)\notin\{f_k(x):k<n\}\bigr\},
\]
a Borel set. For every $x$, the map $n\mapsto f_n(x)$ restricted to $\{n:x\in D_n\}$ is a bijection onto $\cls xE$.

\subsection{Kernels and defects}

\begin{definition}\label{def:kernel}
A \emph{kernel} on $E$ is a Borel function $p\colon E\to[0,1]$ such that, for every $x\in X$, the function $p^x=p(x,\cdot)$ is a probability vector on $\cls xE$, that is, $\sum_{z\in\cls xE}p(x,z)=1$. The \emph{defect} of $p$ is the function $\partial p\colon E\to[0,2]$,
\[
\partial p(x,y)=\|p^x-p^y\|_1=\sum_{z\in\cls xE}|p(x,z)-p(y,z)|.
\]
\end{definition}

The following inequality is used to compare averages of kernels, here and in Section~\ref{sec:limsup}.

\begin{lemma}\label{lem:mixing}
Let $w=(w_i)_{i\in\N}$ and $w'=(w'_i)_{i\in\N}$ be probability vectors on $\N$, and let $\mu_i,\nu_i$ \textup{(}$i\in\N$\textup{)} be probability vectors on a countable set. Then
\[
\Bigl\|\sum_iw_i\mu_i-\sum_iw'_i\nu_i\Bigr\|_1\le\sum_iw_i\|\mu_i-\nu_i\|_1+\|w-w'\|_1.
\]
\end{lemma}

\begin{proof}
The difference equals $\sum_iw_i(\mu_i-\nu_i)+\sum_i(w_i-w'_i)\nu_i$, and the second sum has $\ell^1$-norm at most $\sum_i|w_i-w'_i|$ because $\|\nu_i\|_1=1$.
\end{proof}

\begin{lemma}\label{lem:defect}
Let $p$ be a kernel on $E$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\partial p$ is a Borel function on $E$. If $p'$ is another kernel, the function $x\mapsto\|p^x-p'^x\|_1$ is Borel on $X$.
\item If $p_1,p_2,\dots$ are kernels on $E$ and $(w_i)_i$ is a probability vector on $\N$, then $q=\sum_iw_ip_i$ is a kernel on $E$ and $\partial q\le\sum_iw_i\,\partial p_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $(x,y)\in E$ we have $\cls yE=\cls xE$, so by the choice of the sets $D_n$
\[
\partial p(x,y)=\sum_{n\in\N}\one_{D_n}(x)\,\bigl|p(x,f_n(x))-p(y,f_n(x))\bigr|.
\]
The maps $(x,y)\mapsto(x,f_n(x))$ and $(x,y)\mapsto(y,f_n(x))$ are Borel maps from $E$ to $E$, so each summand is Borel, and so is $\partial p$. In the same way $\|p^x-p'^x\|_1=\sum_n\one_{D_n}(x)\,|p(x,f_n(x))-p'(x,f_n(x))|$ is Borel.

(b) $q$ is Borel as a pointwise convergent series of Borel functions, and $q^x=\sum_iw_ip_i^x$ is a probability vector on $\cls xE$. Lemma~\ref{lem:mixing} with $w'=w$, $\mu_i=p_i^x$ and $\nu_i=p_i^y$ gives $\partial q(x,y)\le\sum_iw_i\,\partial p_i(x,y)$.
\end{proof}

\begin{lemma}\label{lem:uniform}
Let $F$ be a finite Borel subequivalence relation of $E$, and put $u_F(x,y)=1/|\cls xF|$ for $(x,y)\in F$ and $u_F(x,y)=0$ for $(x,y)\in E\setminus F$. Then $u_F$ is a kernel on $E$ and $\partial u_F=2\cdot\one_{E\setminus F}$.
\end{lemma}

\begin{proof}
The function $x\mapsto|\cls xF|=\sum_n\one_{D_n}(x)\one_F(x,f_n(x))$ is Borel, so $u_F$ is Borel, and $u_F^x$ is the uniform probability vector on $\cls xF$. If $(x,y)\in F$, then $\cls xF=\cls yF$ and $u_F^x=u_F^y$. If $(x,y)\in E\setminus F$, then $u_F^x$ and $u_F^y$ are probability vectors with disjoint supports, so $\|u_F^x-u_F^y\|_1=2$.
\end{proof}

\begin{definition}[Jackson--Kechris--Louveau \cite{JKL}]\label{def:amenable}
A CBER $E$ is \emph{Borel amenable} if there are kernels $p_1,p_2,\dots$ on $E$ such that $\partial p_n(x,y)\to0$ for every $(x,y)\in E$.
\end{definition}

\subsection{Measure-hyperfiniteness}

\begin{definition}\label{def:mhf}
Let $\mu\in\Prob(X)$. The CBER $E$ is \emph{$\mu$-hyperfinite} if there is a Borel set $A\subseteq X$ with $\mu(A)=1$ such that $E|A$ is hyperfinite. It is \emph{measure-hyperfinite} if it is $\mu$-hyperfinite for every $\mu\in\Prob(X)$.
\end{definition}

Some authors require the set $A$ in Definition~\ref{def:mhf} to be $E$-invariant, or consider only $E$-quasi-invariant $\mu$ (those for which $\mu([B]_E)=0$ whenever $\mu(B)=0$). This gives the same notion of measure-hyperfiniteness, by the following construction (see the remark following \cite[Theorem~3.1]{Kec93}). For $\mu\in\Prob(X)$ the measure $\mu'=\sum_n2^{-n}(f_n)_*\mu$ is $E$-quasi-invariant (if $\mu'(B)=0$, then $\mu(f_n^{-1}(B))=0$ for all $n$, so $\mu([B]_E)=0$ as $[B]_E=\bigcup_nf_n^{-1}(B)$, and $\mu'([B]_E)=\mu([B]_E)$ as $[B]_E$ is $E$-invariant), and $\mu\le2\mu'$ as $f_1=\id$. If $E|A$ is hyperfinite with $\mu'(A)=1$, then the $E$-invariant Borel set $X\setminus[X\setminus A]_E\subseteq A$ is $\mu'$-conull, hence $\mu$-conull, and the restriction of $E$ to it is hyperfinite.

The following proposition collects the known implications and those that follow from the definitions. Part (d) is the theorem of Connes, Feldman and Weiss; parts (b), (c) and (d) are the implications (1)$\Rightarrow$(2), (3)$\Rightarrow$(2) and (1)$\Rightarrow$(3) of Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:known}
Let $E$ be a CBER on $X$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{known:hf} \textup{(}\cite{JKL}; see \cite[Proposition~9.3]{Kec24}\textup{)} If $E$ is hyperfinite, then $E$ is Borel amenable.
\item\label{known:12} If $E$ is Borel amenable, then for every $\pi\in\Prob(E)$ there are kernels $p_n$ on $E$ with $\partial p_n\to0$ $\pi$-almost everywhere.
\item\label{known:32} If $E$ is measure-hyperfinite, then for every $\pi\in\Prob(E)$ there are kernels $p_n$ on $E$ with $\partial p_n\to0$ $\pi$-almost everywhere.
\item\label{known:cfw} \textup{(}Connes--Feldman--Weiss \cite{CFW}; see \cite[Theorem~9.21]{Kec24}\textup{)} If $E$ is Borel amenable, then $E$ is measure-hyperfinite.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $E=\bigcup_nF_n$ with $F_1\subseteq F_2\subseteq\cdots$ finite Borel subequivalence relations. By Lemma~\ref{lem:uniform}, $\partial u_{F_n}=2\cdot\one_{E\setminus F_n}$, and this tends to $0$ at every pair of $E$.

(b) A sequence of kernels as in Definition~\ref{def:amenable} has $\partial p_n\to0$ everywhere on $E$.

(c) Let $\pi\in\Prob(E)$ and let $\mu=\frac12\bigl((\pr_1)_*\pi+(\pr_2)_*\pi\bigr)$. Choose a Borel set $A\subseteq X$ with $\mu(A)=1$ and finite Borel equivalence relations $F_1\subseteq F_2\subseteq\cdots$ on $A$ with union $E|A$. Then $\tilde F_n=F_n\cup\{(x,x):x\in X\}$ is a finite Borel subequivalence relation of $E$, and $\partial u_{\tilde F_n}=2\cdot\one_{E\setminus\tilde F_n}$ by Lemma~\ref{lem:uniform}. Since
\[
\pi\bigl(E\setminus(A\times A)\bigr)\le(\pr_1)_*\pi(X\setminus A)+(\pr_2)_*\pi(X\setminus A)=2\mu(X\setminus A)=0,
\]
$\pi$-almost every pair lies in $E|A$, and every pair of $E|A$ lies in $\tilde F_n$ for all large $n$. Hence $\partial u_{\tilde F_n}\to0$ $\pi$-almost everywhere.

(d) A Borel amenable $E$ is $\mu$-amenable in the sense of \cite[\S9.4]{Kec24} for every $\mu\in\Prob(X)$ (take $A=X$ there), hence $\mu$-hyperfinite by \cite[Theorem~9.21, (ii)$\Rightarrow$(i)]{Kec24}. Kechris attributes this implication to Connes, Feldman and Weiss \cite{CFW}, who prove it for $E$-quasi-invariant $\mu$ and amenability defined by invariant means.
\end{proof}

\subsection{Achievable functions}
The proofs of Theorems~\ref{thm:main} and~\ref{thm:frechet} work with upper bounds for upper limits of defects rather than with individual sequences of kernels: they show that the constant $0$ is such a bound, using closure properties of the class of these bounds (Lemma~\ref{lem:elementary} and Corollary~\ref{cor:limsup}).

\begin{definition}\label{def:achievable}
A function $\delta\colon E\to[0,2]$, not required to be Borel, is \emph{achievable} if there are kernels $q_1,q_2,\dots$ on $E$ with
\[
\limsup_{m\to\infty}\partial q_m(x,y)\le\delta(x,y)\qquad\text{for every }(x,y)\in E.
\]
We write $\cA(E)$ for the set of achievable functions.
\end{definition}

Thus $E$ is Borel amenable if and only if $0\in\cA(E)$, and $\partial p\in\cA(E)$ for every kernel $p$ (take $q_m=p$).

\begin{lemma}\label{lem:elementary}
Let $E$ be a CBER.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{elem:up} If $\delta\in\cA(E)$ and $\delta\le\delta'\le2$, then $\delta'\in\cA(E)$.
\item\label{elem:convex} If $\delta_1,\dots,\delta_k\in\cA(E)$ and $\lambda_1,\dots,\lambda_k\ge0$ with $\sum_i\lambda_i=1$, then $\sum_i\lambda_i\delta_i\in\cA(E)$.
\item\label{elem:sub} If $F$ is a Borel amenable Borel subequivalence relation of $E$ \textup{(}that is, $0\in\cA(F)$\textup{)}, then $2\cdot\one_{E\setminus F}\in\cA(E)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The kernels witnessing $\delta\in\cA(E)$ witness $\delta'\in\cA(E)$.

(b) Let $(q_{i,m})_m$ witness $\delta_i\in\cA(E)$ and put $q_m=\sum_i\lambda_iq_{i,m}$. By Lemma~\ref{lem:defect}(b), $\partial q_m\le\sum_i\lambda_i\,\partial q_{i,m}$, hence $\limsup_m\partial q_m\le\sum_i\lambda_i\limsup_m\partial q_{i,m}\le\sum_i\lambda_i\delta_i$.

(c) Let $p_n$ be kernels on $F$ whose defects, computed in $F$, tend to $0$ at every pair of $F$. Extend each $p_n$ by $0$ on $E\setminus F$. Since $\cls xF\subseteq\cls xE$, the extensions $\tilde p_n$ are kernels on $E$, their defects agree on $F$ with those computed in $F$, and they are at most $2$ on $E\setminus F$. So $\limsup_n\partial\tilde p_n\le2\cdot\one_{E\setminus F}$.
\end{proof}

\section{Diagonal averaging}\label{sec:limsup}

In this section $E$ is a CBER on a standard Borel space $X$, and $f_1=\id,f_2,\dots$ are the Borel maps of \eqref{eq:fn}. We prove that the class $\cA(E)$ of achievable functions is closed under pointwise upper limits of sequences. Together with Lemma~\ref{lem:elementary}, this is what Section~\ref{sec:proof} uses about $\cA(E)$, and it is the input for Section~\ref{sec:frechet}. It is derived from the following statement about double arrays of kernels.

\begin{theorem}\label{thm:limsup}
Let $p_{i,j}$ \textup{(}$i,j\in\N$\textup{)} be kernels on $E$. There are kernels $q_m$ \textup{(}$m\in\N$\textup{)} on $E$ such that
\[
\limsup_{m\to\infty}\partial q_m(x,y)\le\limsup_{i\to\infty}\,\limsup_{j\to\infty}\partial p_{i,j}(x,y)\qquad\text{for every }(x,y)\in E.
\]
\end{theorem}

\begin{corollary}\label{cor:limsup}
If $\delta_1,\delta_2,\ldots\in\cA(E)$, then $\limsup_i\delta_i\in\cA(E)$.
\end{corollary}

\begin{proof}
For each $i$ let $(p_{i,j})_{j\in\N}$ be kernels with $\limsup_j\partial p_{i,j}\le\delta_i$ on $E$. The kernels $q_m$ of Theorem~\ref{thm:limsup} satisfy $\limsup_m\partial q_m\le\limsup_i\limsup_j\partial p_{i,j}\le\limsup_i\delta_i$.
\end{proof}

\begin{corollary}\label{cor:union}
Let $E_1\subseteq E_2\subseteq\cdots$ be Borel amenable CBERs on $X$. Then $E=\bigcup_nE_n$ is Borel amenable.
\end{corollary}

\begin{proof}
$E$ is a CBER, and each $E_n$ is a Borel subequivalence relation of $E$ with $0\in\cA(E_n)$. By Lemma~\ref{lem:elementary}\ref{elem:sub}, $\delta_n=2\cdot\one_{E\setminus E_n}$ belongs to $\cA(E)$. Every $(x,y)\in E$ lies in $E_n$ for all large $n$, so $\limsup_n\delta_n=0$ on $E$, and $0\in\cA(E)$ by Corollary~\ref{cor:limsup}.
\end{proof}

See \cite[Proposition~9.11(v)]{Kec24} for the weaker conclusion that such a union is $2$-amenable (Definition~\ref{def:frechet}), credited there to \cite[2.15]{JKL}.

\subsection{Common columns and almost common rows}

For the rest of the section fix kernels $p_{i,j}$ as in Theorem~\ref{thm:limsup} and write
\[
\rho_i=\limsup_{j\to\infty}\partial p_{i,j}\colon E\to[0,2],
\]
a Borel function. We explain what the kernels $q_m$ have to look like.

At a fixed pair $(x,y)\in E$ and a fixed row $i$, the defects $\partial p_{i,j}(x,y)$ eventually lie below $\rho_i(x,y)+1/i$, but the column from which on this holds depends on the pair. For this reason kernels of the form $q_m=p_{m,j(m)}$, for a fixed sequence $j\colon\N\to\N$, do not suffice in general:

\begin{example}\label{ex:diagonal}
In this example $X'\subseteq2^\N$ is the Borel set of sequences with infinitely many $1$'s, and $E$ is the relation of eventual equality on $X'$, that is, the restriction of $E_0$ to $X'$. For $i\in\N$ let $F_i=\{(x,y)\in X'\times X':x(n)=y(n)\text{ for all }n\ge i\}$, a finite Borel subequivalence relation of $E$ with classes of size $2^{i-1}$, and let $u_{F_i}$ be the uniform kernel on the classes of $F_i$. Then $\partial u_{F_i}=2\cdot\one_{E\setminus F_i}$ by Lemma~\ref{lem:uniform}. For $x\in X'$ let $n_1(x)<n_2(x)<\cdots$ enumerate $\{n:x(n)=1\}$, put $\psi_i(x)=n_{i+1}(x)-n_i(x)$, a Borel function, and define
\[
p_{i,j}^x=\begin{cases}u_{F_i}^x&\text{if }j\ge\psi_i(x),\\ \delta_x&\text{if }j<\psi_i(x).\end{cases}
\]
These are kernels. For $(x,y)\in E$ and $j\ge\max(\psi_i(x),\psi_i(y))$ we have $\partial p_{i,j}(x,y)=\partial u_{F_i}(x,y)$, which vanishes as soon as $x(n)=y(n)$ for all $n\ge i$. Hence $\limsup_i\limsup_j\partial p_{i,j}=0$ on $E$. Now let $j\colon\N\to\N$ be any sequence, and let $x\in X'$ have its $1$'s exactly at $n_1=1$ and $n_{i+1}=n_i+j(i)+1$, so that $\psi_i(x)>j(i)$ for all $i$. Let $y\in\cls xE$, $y\ne x$. For every $m$ we have $p^x_{m,j(m)}=\delta_x$, while $p^y_{m,j(m)}$ is $\delta_y$ or $u_{F_m}^y$ and in either case gives mass at most $2^{1-m}$ to $x$. Since $\|\delta_x-\nu\|_1=2-2\nu(x)$ for a probability vector $\nu$,
\[
\partial p_{m,j(m)}(x,y)\ge2-2^{2-m}\longrightarrow2\qquad(m\to\infty).
\]
So for every sequence $j$ there is $x\in X'$ such that $\partial p_{m,j(m)}(x,y)\to2$ for every $y\in\cls xE$ with $y\ne x$.
\end{example}

Returning to the kernels $p_{i,j}$ fixed above, the kernel $q_m$ will therefore be an average of entries of the array, with weights depending on the point. To bound $\partial q_m(x,y)$ we have to compare $q_m^x$ with $q_m^y$, and the only information available is the comparison of $p_{i,j}^x$ with $p_{i,j}^y$ \emph{for the same cell} $(i,j)$: vectors $p^x_{i,j}$ and $p^y_{i',j'}$ from different cells may have disjoint supports. Our estimate compares $p^x_{i,j}$ with $p^y_{i,j}$ cell by cell, so it needs the weights that $x$ and $y$ give to each cell to be almost equal. We therefore let all points use the same column $m$, and let a point $x$ average the rows $1,\dots,h_m(x)$ of that column. The height $h_m(x)$ has to satisfy two requirements:
\begin{enumerate}[label=(R\arabic*)]
\item\label{R:good} every row $i\le h_m(x)$ has, in column $m$, already reached its threshold at $x$;
\item\label{R:lip} $|h_m(x)-h_m(y)|\le1$ for related $x,y$ and all large $m$.
\end{enumerate}
By the mixing inequality (Lemma~\ref{lem:mixing}), an average over $h$ rows changes by at most $2/h$ in $\ell^1$ when one row is added, so \ref{R:lip} is enough. Heights with \ref{R:good} and \ref{R:lip} are constructed in Lemma~\ref{lem:staircase}.

\subsection{Staircases}

The next lemma produces the heights. It concerns only Borel functions on $X$ and the relation $E$. Put
\[
N_i(x)=\{f_1(x),\dots,f_i(x)\}\qquad(i\in\N,\ x\in X).
\]
These are finite subsets of $\cls xE$ that contain $x$ (as $f_1=\id$), increase with $i$, and exhaust $\cls xE$.

\begin{lemma}\label{lem:staircase}
Let $L_1,L_2,\ldots\colon X\to\N$ be Borel functions. There are Borel functions $h_m\colon X\to\{0,1,2,\dots\}$ \textup{(}$m\in\N$\textup{)} with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $x\in X$ the sequence $(h_m(x))_m$ is nondecreasing and tends to infinity.
\item $L_i(x)\le m$ whenever $x\in X$, $m\in\N$ and $1\le i\le h_m(x)$.
\item For every $(x,y)\in E$ we have $|h_m(x)-h_m(y)|\le1$ for all sufficiently large $m$.
\end{enumerate}
\end{lemma}

Properties (a) and (b) alone hold for $h_m(x)=\max\{i\in\{0,\dots,m\}:L_k(x)\le m\text{ for all }k\le i\}$. For (c), a point has to take into account the thresholds of nearby points before it admits a new row. This is done by the recursion \eqref{eq:staircase}: $\ell_i(x)$ is the column from which on $x$ admits the rows $1,\dots,i$, and $x$ admits row $i$ only after every $z\in N_i(x)$ has admitted row $i-1$. Figure~\ref{fig:staircase} shows the resulting staircases.

\begin{proof}
Define Borel functions $\ell_i\colon X\to\{0,1,2,\dots\}$ by $\ell_0=0$ and
\begin{equation}\label{eq:staircase}
\ell_i(x)=\max\Bigl(\{i,\ L_i(x)\}\cup\{\ell_{i-1}(f_k(x)):k\le i\}\Bigr)\qquad(i\ge1).
\end{equation}
By induction on $i$ each $\ell_i$ is Borel, since $f_k$ and $\ell_{i-1}$ are. Taking $k=1$ shows $\ell_{i-1}\le\ell_i$; moreover $\ell_i\ge i$ and $\ell_i\ge L_i$. Put
\[
h_m(x)=\max\{i\ge0:\ell_i(x)\le m\}.
\]
The set on the right contains $0$ and, as $\ell_i\ge i$, is contained in $\{0,\dots,m\}$; since $\ell_i(x)$ is nondecreasing in $i$, it equals $\{0,1,\dots,h_m(x)\}$. Consequently $\{x:h_m(x)\ge k\}=\{x:\ell_k(x)\le m\}$ for $k\ge0$, so $h_m$ is Borel.

(a) The set $\{i:\ell_i(x)\le m\}$ increases with $m$, so $h_m(x)\le h_{m+1}(x)$; and $h_m(x)\ge k$ as soon as $m\ge\ell_k(x)$.

(b) If $1\le i\le h_m(x)$, then $L_i(x)\le\ell_i(x)\le m$.

(c) Let $(x,y)\in E$ and choose $I\in\N$ with $y\in N_I(x)$ and $x\in N_I(y)$. Let $m\ge\max(\ell_I(x),\ell_I(y))$; then $h_m(x),h_m(y)\ge I$ by the proof of (a). Put $a=h_m(x)$. Since $a\ge I\ge1$, we have $y\in N_I(x)\subseteq N_a(x)$, so \eqref{eq:staircase} gives $\ell_{a-1}(y)\le\ell_a(x)\le m$, that is, $h_m(y)\ge a-1$. By symmetry $h_m(x)\ge h_m(y)-1$.
\end{proof}

In the language of Figure~\ref{fig:staircase}, the proof of (c) shows that from row $I$ on the staircases of $x$ and $y$ interleave: $\ell_{i-1}(y)\le\ell_i(x)$ and $\ell_{i-1}(x)\le\ell_i(y)$ for $i\ge I$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.6cm,y=0.6cm]
  \def\lx{{0,2,3,5,8,10,13,15}}
  \foreach \i in {1,...,7}{
    \pgfmathtruncatemacro{\a}{\lx[\i]}
    \fill[blue!12] (\a-0.5,\i-0.5) rectangle (16.5,\i+0.5);
  }
  \foreach \i in {1,...,7}{
    \foreach \j in {1,...,16}{
      \fill[black!35] (\j,\i) circle (1.1pt);
    }
  }
  \draw[blue!70!black, very thick]
    (1.5,0.5) -- (1.5,1.5) -- (2.5,1.5) -- (2.5,2.5) -- (4.5,2.5) -- (4.5,3.5)
    -- (7.5,3.5) -- (7.5,4.5) -- (9.5,4.5) -- (9.5,5.5) -- (12.5,5.5) -- (12.5,6.5)
    -- (14.5,6.5) -- (14.5,7.5);
  \draw[red!75!black, very thick, dashed]
    (0.5,0.5) -- (0.5,1.5) -- (3.5,1.5) -- (3.5,2.5) -- (5.5,2.5) -- (5.5,3.5)
    -- (6.5,3.5) -- (6.5,4.5) -- (10.5,4.5) -- (10.5,5.5) -- (11.5,5.5) -- (11.5,6.5)
    -- (15.5,6.5) -- (15.5,7.5);
  \draw[black!60, rounded corners=2pt] (6.6,0.4) rectangle (7.4,7.6);
  \foreach \i in {1,2,3}{ \fill[blue!70!black] (7,\i) circle (3pt); }
  \foreach \i in {1,2,3,4}{ \draw[red!75!black, thick] (7,\i) circle (5pt); }
  \draw[->] (0.5,0) -- (17.2,0) node[right] {$j$};
  \draw[->] (0,0.5) -- (0,8.2) node[above] {$i$};
  \foreach \j in {1,4,10,13,16} \node[below] at (\j,0) {\scriptsize $\j$};
  \node[below] at (7,0) {\scriptsize $m=7$};
  \foreach \i in {1,...,7} \node[left] at (0,\i) {\scriptsize $\i$};
  \node[blue!70!black, right] at (16.6,3.0) {\small $x$};
  \node[red!75!black, right] at (16.6,6.8) {\small $y$};
\end{tikzpicture}
\caption{The double array $(p_{i,j})$, with the row index $i$ on the vertical axis and the column index $j$ on the horizontal axis. The point $x$ admits the cell $(i,j)$ once $j\ge\ell_i(x)$ (shaded region, solid staircase); the dashed staircase is that of a point $y$ related to $x$. Here $(\ell_i(x))_{i\le7}=(2,3,5,8,10,13,15)$ and $(\ell_i(y))_{i\le7}=(1,4,6,7,11,12,16)$; the staircases interleave, $\ell_{i-1}(y)\le\ell_i(x)$ and $\ell_{i-1}(x)\le\ell_i(y)$. In column $m=7$ the kernel $q_7$ averages rows $1,\dots,h_7(x)=3$ at $x$ (dots) and rows $1,\dots,h_7(y)=4$ at $y$ (circles).}
\label{fig:staircase}
\end{figure}

\subsection{Proof of Theorem~\ref{thm:limsup}}

\emph{Thresholds.} For $i\in\N$ and $x\in X$ let $L_i(x)$ be the least $L\in\N$ such that
\begin{equation}\label{eq:threshold}
\partial p_{i,j}(x,f_n(x))\le \rho_i(x,f_n(x))+\tfrac1i\qquad\text{for all }j\ge L\text{ and all }n\le i.
\end{equation}
Such an $L$ exists: for each of the finitely many $n\le i$, the upper limit of $\partial p_{i,j}(x,f_n(x))$ as $j\to\infty$ is $\rho_i(x,f_n(x))$, so the inequality holds for all large $j$. (The term $1/i$ is needed because a sequence can exceed its upper limit infinitely often, whereas every strictly larger bound holds eventually.) The function $L_i$ is Borel: the maps $x\mapsto\partial p_{i,j}(x,f_n(x))$ and $x\mapsto \rho_i(x,f_n(x))$ are Borel, being compositions of Borel functions on $E$ with the Borel map $x\mapsto(x,f_n(x))$ from $X$ to $E$, and $\{x:L_i(x)\le L\}$ is the intersection over $j\ge L$ and $n\le i$ of the sets where \eqref{eq:threshold} holds for that $j$ and $n$. Thus \eqref{eq:threshold} says that at $x$ row $i$ has reached its threshold, simultaneously for all $y\in N_i(x)$, from column $L_i(x)$ on.

\emph{Kernels.} Let $h_m$ be the functions given by Lemma~\ref{lem:staircase} for these $L_i$, put $\bar h_m=\max(h_m,1)$, and define
\[
q_m^x=\frac1{\bar h_m(x)}\sum_{i=1}^{\bar h_m(x)}p^x_{i,m}\qquad(m\in\N,\ x\in X).
\]
Each $q_m^x$ is a probability vector on $\cls xE$, and
\[
q_m(x,z)=\sum_{h\ge1}\one_{\{\bar h_m=h\}}(x)\,\frac1h\sum_{i\le h}p_{i,m}(x,z)\qquad\bigl((x,z)\in E\bigr)
\]
is Borel on $E$ because $\bar h_m$ is Borel. So $q_m$ is a kernel.

\emph{The estimate.} For $h\in\N$ let $u_h$ be the uniform probability vector on $\{1,\dots,h\}$, regarded as a probability vector on $\N$. For $1\le t\le H$,
\[
\|u_t-u_H\|_1=t\Bigl(\frac1t-\frac1H\Bigr)+\frac{H-t}H=\frac{2(H-t)}H.
\]
Fix $(x,y)\in E$ and choose $I\in\N$ with $y\in N_I(x)$. Fix an integer $k\ge I$ and put
\[
s_k=\sup_{i\ge k}\Bigl(\rho_i(x,y)+\frac1i\Bigr).
\]
By Lemma~\ref{lem:staircase}(a),(c) there is $m_0$ such that for all $m\ge m_0$ we have $h_m(x)\ge k$, $h_m(y)\ge1$ and $|h_m(x)-h_m(y)|\le1$. Let $m\ge m_0$, and write $h=h_m(x)$ and $h'=h_m(y)$; then $\bar h_m(x)=h$, $\bar h_m(y)=h'$ and $\|u_h-u_{h'}\|_1\le2/\max(h,h')\le2/h$. The mixing inequality (Lemma~\ref{lem:mixing}), applied with $w=u_h$, $w'=u_{h'}$, $\mu_i=p^x_{i,m}$ and $\nu_i=p^y_{i,m}$, gives
\[
\partial q_m(x,y)\le\frac1h\sum_{i=1}^h\partial p_{i,m}(x,y)+\frac2h.
\]
Each row $i<k$ contributes at most $2$ to the sum. Let $k\le i\le h$. Then $I\le i$, so $y\in N_I(x)\subseteq N_i(x)$, that is, $y=f_n(x)$ for some $n\le i$; and $L_i(x)\le m$ by Lemma~\ref{lem:staircase}(b). By \eqref{eq:threshold}, $\partial p_{i,m}(x,y)\le \rho_i(x,y)+1/i\le s_k$. Hence
\[
\partial q_m(x,y)\le\frac{2(k-1)}h+s_k+\frac2h\qquad(m\ge m_0).
\]
As $m\to\infty$, $h=h_m(x)\to\infty$ by Lemma~\ref{lem:staircase}(a), so $\limsup_m\partial q_m(x,y)\le s_k$. This holds for every $k\ge I$, and $\lim_ks_k=\limsup_i\bigl(\rho_i(x,y)+1/i\bigr)=\limsup_i\rho_i(x,y)$. Therefore
\[
\limsup_{m\to\infty}\partial q_m(x,y)\le\limsup_{i\to\infty}\rho_i(x,y)=\limsup_{i\to\infty}\,\limsup_{j\to\infty}\partial p_{i,j}(x,y).
\]
This proves Theorem~\ref{thm:limsup}.\qed

\section{Iterated Fréchet filters}\label{sec:frechet}

Jackson, Kechris and Louveau \cite[\S2.4]{JKL} introduced a transfinite hierarchy of weakenings of Borel amenability, in which the convergence $\partial p_n\to0$ is required only along an iterated Fréchet filter. We follow the presentation in \cite[\S9.2]{Kec24} and show that the hierarchy coincides with Borel amenability (Theorem~\ref{thm:frechet}).

\subsection{Upper limits along filters}

A \emph{filter} on $\N$ is a nonempty family $\cF$ of subsets of $\N$ that is closed under supersets and finite intersections and does not contain $\varnothing$. The \emph{Fréchet filter} is $\Fr=\{A\subseteq\N:\N\setminus A\text{ is finite}\}$. For a filter $\cF$ and a bounded sequence $v=(v_n)_{n\in\N}$ of reals put
\[
\limsup_{\cF}v=\inf_{A\in\cF}\ \sup_{n\in A}v_n .
\]
We record three facts. A bounded sequence of nonnegative reals converges to $0$ along $\cF$ in the sense of \cite[\S9.2]{Kec24} (for every $\eps>0$ there is $A\in\cF$ with $v_n<\eps$ for all $n\in A$) if and only if $\limsup_{\cF}v=0$. Next, $\limsup_{\Fr}v=\limsup_nv_n$, because every cofinite set contains a set $\{n,n+1,\dots\}$ and these sets are cofinite. Finally, if $v_n=c$ for all $n$ then $\limsup_{\cF}v=c$, since members of $\cF$ are nonempty.

Fix a bijection $\langle\cdot,\cdot\rangle\colon\N\times\N\to\N$. For a sequence $(\cF_m)_{m\in\N}$ of filters on $\N$, the \emph{Fréchet sum} is
\[
\Fr\otimes(\cF_m)=\bigl\{A\subseteq\N:\ \{n:\langle m,n\rangle\in A\}\in\cF_m\text{ for all but finitely many }m\bigr\},
\]
a filter on $\N$. This is the filter $\cF\otimes(\cF_m)$ of \cite[\S9.2]{Kec24} with $\cF=\Fr$. For a bounded sequence $v$ and $m\in\N$ write $v^{(m)}=(v_{\langle m,n\rangle})_{n\in\N}$ for the $m$-th row of $v$.

\begin{lemma}[Fubini identity]\label{lem:fubini}
For filters $\cF_m$ on $\N$ and every bounded real sequence $v$,
\[
\limsup_{\Fr\otimes(\cF_m)}v=\limsup_{m\to\infty}\ \limsup_{\cF_m}v^{(m)}.
\]
\end{lemma}

\begin{proof}
Put $u_m=\limsup_{\cF_m}v^{(m)}$.

($\le$) Let $r>\limsup_mu_m$. There is $M$ with $u_m<r$ for all $m\ge M$, and for each such $m$ there is $A_m\in\cF_m$ with $\sup_{n\in A_m}v_{\langle m,n\rangle}<r$. The set $A=\{\langle m,n\rangle:m\ge M,\ n\in A_m\}$ belongs to $\Fr\otimes(\cF_m)$, and $\sup_Av\le r$. Hence $\limsup_{\Fr\otimes(\cF_m)}v\le r$.

($\ge$) Let $A\in\Fr\otimes(\cF_m)$. For all but finitely many $m$ the row $A^{(m)}=\{n:\langle m,n\rangle\in A\}$ belongs to $\cF_m$, and then $u_m\le\sup_{n\in A^{(m)}}v_{\langle m,n\rangle}\le\sup_Av$. Hence $\limsup_mu_m\le\sup_Av$, and taking the infimum over $A$ gives the claim.
\end{proof}

For each countable limit ordinal $\lambda$ fix an increasing sequence $1\le\alpha_1<\alpha_2<\cdots$ of ordinals with supremum $\lambda$. Following \cite[\S9.2]{Kec24}, the \emph{iterated Fréchet filters} $\Fr_\alpha$, $1\le\alpha<\omega_1$, are defined by
\[
\Fr_1=\Fr,\qquad\Fr_{\beta+1}=\Fr\otimes(\Fr_\beta)_{m\in\N},\qquad\Fr_\lambda=\Fr\otimes(\Fr_{\alpha_m})_{m\in\N}\quad(\lambda\text{ limit}).
\]
(In \cite{Kec24} the cofinal sequence is indexed from $0$, and $\Fr\otimes\Fr_\beta$ denotes the Fréchet sum of the constant sequence.) For $\alpha>1$ we thus have $\Fr_\alpha=\Fr\otimes(\Fr_{\beta_m})$ with $\beta_m<\alpha$ for all $m$: $\beta_m=\beta$ if $\alpha=\beta+1$, and $\beta_m=\alpha_m$ if $\alpha$ is a limit. Every cofinite set belongs to $\Fr_\alpha$ (for $\alpha>1$, all but finitely many of its rows are equal to $\N$, which belongs to every filter), so $\Fr_\alpha$ is a free filter in the sense of \cite[\S9.2]{Kec24}. The filters depend on the choice of the bijection and of the cofinal sequences; as noted in \cite[\S9.2]{Kec24}, they are independent of these choices up to the equivalence of filters considered there. The results below hold for every choice.

\begin{definition}[{\cite[\S2.4]{JKL}, \cite[Definitions~9.8 and~9.9]{Kec24}}]\label{def:frechet}
Let $1\le\alpha<\omega_1$. A CBER $E$ is \emph{$\alpha$-amenable} if there are kernels $p_n$ \textup{(}$n\in\N$\textup{)} on $E$ with
\[
\limsup_{\Fr_\alpha}\bigl(\partial p_n(x,y)\bigr)_{n\in\N}=0\qquad\text{for every }(x,y)\in E.
\]
It is \emph{Fréchet-amenable} if it is $\alpha$-amenable for some $\alpha$.
\end{definition}

By the facts recorded above, $1$-amenability is Borel amenability (Definition~\ref{def:amenable}).

\subsection{The hierarchy collapses}

\begin{proposition}\label{prop:collapse}
Let $E$ be a CBER, $1\le\alpha<\omega_1$, and $p_n$ \textup{(}$n\in\N$\textup{)} kernels on $E$. Then the function
\[
\delta_\alpha(x,y)=\limsup_{\Fr_\alpha}\bigl(\partial p_n(x,y)\bigr)_{n\in\N}\qquad\bigl((x,y)\in E\bigr)
\]
belongs to $\cA(E)$.
\end{proposition}

\begin{proof}
We use induction on $\alpha$, for all sequences of kernels simultaneously. For $\alpha=1$, $\delta_1=\limsup_n\partial p_n$, and the kernels $p_n$ themselves witness $\delta_1\in\cA(E)$. Let $\alpha>1$ and write $\Fr_\alpha=\Fr\otimes(\Fr_{\beta_m})$ with $\beta_m<\alpha$. For $m\in\N$ the kernels $p^{(m)}_n=p_{\langle m,n\rangle}$ form the $m$-th row of $(p_n)$, and by the induction hypothesis
\[
\delta^{(m)}(x,y)=\limsup_{\Fr_{\beta_m}}\bigl(\partial p_{\langle m,n\rangle}(x,y)\bigr)_{n\in\N}
\]
belongs to $\cA(E)$. By Corollary~\ref{cor:limsup}, $\limsup_m\delta^{(m)}\in\cA(E)$. Lemma~\ref{lem:fubini}, applied at each pair $(x,y)$ to the sequence $v_n=\partial p_n(x,y)$, shows $\limsup_m\delta^{(m)}=\delta_\alpha$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frechet}]
(a) If $E$ is $\alpha$-amenable, witnessed by kernels $p_n$, then $\delta_\alpha=0$, and Proposition~\ref{prop:collapse} gives $0\in\cA(E)$, that is, $E$ is Borel amenable.

Conversely, Borel amenability implies $\alpha$-amenability: this follows from $\Fr_1\le\Fr_\alpha$ in the quasi-order of \cite[\S9.2]{Kec24}, and also directly as follows. Let $(p_n)$ witness Borel amenability and let $\alpha>1$, $\Fr_\alpha=\Fr\otimes(\Fr_{\beta_m})$. Put $p'_{\langle m,n\rangle}=p_m$. For $(x,y)\in E$ the $m$-th row of $(\partial p'_k(x,y))_k$ is the constant sequence $\partial p_m(x,y)$, whose upper limit along $\Fr_{\beta_m}$ is $\partial p_m(x,y)$. By Lemma~\ref{lem:fubini}, $\limsup_{\Fr_\alpha}(\partial p'_k(x,y))_k=\limsup_m\partial p_m(x,y)=0$.

(b) For Borel amenable $E_n$ this is Corollary~\ref{cor:union}. If each $E_n$ is Fréchet-amenable, then each $E_n$ is Borel amenable by (a), and Corollary~\ref{cor:union} applies.
\end{proof}

The only facts about the filters used in the proof of Theorem~\ref{thm:frechet}(a) are Lemma~\ref{lem:fubini}, the equality $\limsup_{\Fr}=\limsup$, and the fact that the filters do not contain $\varnothing$. It therefore applies for every choice of the bijection and of the cofinal sequences, and to every filter obtained from $\Fr$ by iterated Fréchet sums.

\section{A pointwise minimax theorem}\label{sec:minimax}

The pointwise bipolar theorem of Bartl and Kupper gives the following minimax principle.

\begin{theorem}\label{thm:minimax}
Let $Z$ be a standard Borel space and let $d_1,d_2,\ldots\colon Z\to[0,1]$ be Borel functions such that
\begin{equation}\label{eq:minimax-hyp}
\inf_j\int d_j\,d\mu=0\qquad\text{for every }\mu\in\Prob(Z).
\end{equation}
Let $\cD$ be a family of functions $Z\to[0,1]$ such that
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item\label{D:gen} $d_j\in\cD$ for every $j$;
\item\label{D:convex} $\cD$ is closed under finite convex combinations;
\item\label{D:limsup} if $\delta_1,\delta_2,\ldots\in\cD$, then the pointwise upper limit $\limsup_i\delta_i$ belongs to $\cD$.
\end{enumerate}
Then the constant function $0$ belongs to $\cD$.
\end{theorem}

Only the generators $d_j$ are assumed Borel. We prove a bound that will also give the quantitative identity in Proposition~\ref{prop:identity}. If $0\le\sigma\le1$ and
\begin{equation}\label{eq:minimax-bound}
\inf_j\int d_j\,d\mu\le\sigma\qquad(\mu\in\Prob(Z)),
\end{equation}
then every family $\cD$ satisfying \ref{D:gen}--\ref{D:limsup} contains a function bounded above by $\sigma$ everywhere.

\begin{lemma}\label{lem:bipolar-indicator}
Let $B$ be a Borel subset of a compact metrizable space $\Omega$, let $g_j\colon\Omega\to[0,1]$ be continuous, and let $0\le c\le1$. Let $H$ be the smallest family of Borel functions $\Omega\to[0,1]$ containing all $g_j$ and closed under finite convex combinations, pointwise lower limits of sequences, and passage to smaller nonnegative Borel functions. Then $c\one_B\in H$ if and only if
\[
\sup_j\int_B g_j\,d\nu\ge c\qquad(\nu\in\Prob(B)).
\]
\end{lemma}

\begin{proof}
For each finite positive Borel measure $\mu$ on $\Omega$ put $M_\mu=\sup_j\int g_j\,d\mu$. Every $h\in H$ satisfies $\int h\,d\mu\le M_\mu$, since this inequality holds for the generators and is preserved by all three operations (Fatou's lemma for lower limits). Applying it to a probability concentrated on $B$ proves necessity.

This bound verifies the regularity hypothesis of Bartl and Kupper. The supremum of integrals over $H$, over its bounded upper semicontinuous members, and over its continuous members is $M_\mu$ in all three cases, since the continuous generators already give that supremum. Thus $H$ is nonempty, closed under passage to smaller nonnegative Borel functions, regular, convex and closed under lower limits. By \cite[Theorem~1]{BK}, $H=H^{\circ\circ}$, where $H^\circ$ consists of the finite positive Borel measures $\mu$ with $M_\mu\le1$. Membership of a nonnegative Borel function $f$ in $H^{\circ\circ}$ means that $\int f\,d\mu\le1$ for every $\mu\in H^\circ$.

Suppose the condition holds and $\mu\in H^\circ$. If $\mu(B)>0$, apply it to $\nu=\mu|_B/\mu(B)$. Then
\[
c\mu(B)\le\sup_j\int_B g_j\,d\mu\le M_\mu\le1.
\]
The bound also holds if $\mu(B)=0$. Hence $c\one_B\in H^{\circ\circ}=H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minimax} and the quantitative bound]
Fix a Borel injection $\iota\colon Z\to2^\N$ and define
\[
J(z)=\bigl(\iota(z),(d_j(z))_j\bigr)\in\Omega=2^\N\times[0,1]^\N .
\]
By Lusin--Souslin \cite[15.2]{Kec95}, $B=J(Z)$ is Borel and $J$ is a Borel isomorphism onto $B$. Put $g_j(u,v)=1-v_j$. Pulling any $\nu\in\Prob(B)$ back to $Z$ in \eqref{eq:minimax-bound} gives $\sup_j\int_B g_j\,d\nu\ge1-\sigma$. Lemma~\ref{lem:bipolar-indicator} gives $(1-\sigma)\one_B\in H$.

Let $\cD^\uparrow$ consist of the functions $f\colon Z\to[0,1]$ that dominate some member of $\cD$. Applying the same operation to minorants in $\cD$ shows that $\cD^\uparrow$ is closed under finite convex combinations and pointwise upper limits. The Borel functions $h\colon\Omega\to[0,1]$ with $1-h\circ J\in\cD^\uparrow$ therefore form a family with all three closure properties of $H$. They include its generators, since $1-g_j\circ J=d_j$. Taking $h=(1-\sigma)\one_B$ gives the constant $\sigma\in\cD^\uparrow$. Some $\delta\in\cD$ thus satisfies $\delta\le\sigma$ everywhere. At $\sigma=0$, nonnegativity forces $\delta=0$.
\end{proof}

\begin{example}\label{ex:triangle}
Let $Z$ have three points and let the $d_j$ be the three singleton indicators, repeated periodically. Each point is a zero of some $d_j$, but the uniform probability gives every $d_j$ integral $1/3$. The family of functions $Z\to[0,1]$ with uniform integral at least $1/3$ satisfies \ref{D:gen}--\ref{D:limsup} (reverse Fatou for bounded functions) and excludes $0$. Testing only point masses would therefore be insufficient.
\end{example}

\begin{example}\label{ex:tail}
Let $Z=\N$ and $d_j=\one_{\{n:n>j\}}$. Then $\int d_j\,d\mu\to0$ for every probability $\mu$. Every finite convex combination of the $d_j$ takes the value $1$ beyond the largest index used. Thus finite convex combinations alone do not give $0$, whereas $\limsup_j d_j=0$.
\end{example}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

This section proves the implication (2)$\Rightarrow$(1) of Theorem~\ref{thm:main} and thereby completes its proof. Theorem~\ref{thm:minimax} applies to a sequence of functions $d_1,d_2,\dots$ fixed in advance, whereas the kernels in condition~(2) depend on $\pi$. Lemma~\ref{lem:dense} provides a countable family of kernels from which every kernel can be approximated in mean, simultaneously for all measures on $X$, and Corollary~\ref{cor:dense} turns this into a statement about defects. Theorem~\ref{thm:minimax} is then applied to the halved defects of the members of the family.

Throughout, $f_1=\id,f_2,\dots$ are the maps of \eqref{eq:fn} and $D_n$ the Borel sets of Section~\ref{sec:prelim}. For a kernel $p$ and $x\in X$ we regard $p^x$ as an element of $\ell^1(\cls xE)$. For two kernels $p,p'$ the function $x\mapsto\|p'^x-p^x\|_1$ is Borel by Lemma~\ref{lem:defect}(a).

\begin{lemma}\label{lem:dense}
Let $E$ be a CBER on a standard Borel space $X$. There is a countable family $\cP$ of kernels on $E$ with the following property: for every kernel $p$ on $E$, every $\mu\in\Prob(X)$ and every $\eps>0$ there is $p'\in\cP$ with
\[
\int_X\|p'^x-p^x\|_1\,d\mu(x)<\eps.
\]
\end{lemma}

Every kernel is a mixture $p^x=\sum_na_n(x)\,\delta_{f_n(x)}$ of Dirac masses at the enumerated points of the class, with Borel weights $a_n$. The family $\cP$ consists of the mixtures whose weight vector $(a_n(x))_n$ is constant on each cell of a finite partition of $X$ into sets from a fixed countable algebra of Borel sets, and is there a finitely supported probability vector with rational entries. Distinct indices $n$ may give the same point $f_n(x)$; the weights are indexed by $n$ and not by the points, so they need not be adjusted to such coincidences. The lemma and its proof are modelled on the countable family of finite Borel subequivalence relations of Conley and Miller \cite[Proposition~1.7.4]{CM}, which is dense with respect to every measure (see Remark~\ref{rem:CM}): there, too, the members of the family are built from finitely many sets taken from a fixed countable family of Borel sets, and density is obtained by approximating Borel sets in measure by such sets.

\begin{proof}
\emph{Kernels as mixtures of Dirac masses.} Let $a_n\colon X\to[0,1]$ $(n\in\N)$ be Borel functions with $\sum_na_n(x)=1$ for every $x$, and write $a=(a_n)_n$. Define
\[
p_a(x,y)=\sum_{n:\,f_n(x)=y}a_n(x)\qquad((x,y)\in E),\qquad\text{that is,}\qquad p_a^x=\sum_{n\in\N}a_n(x)\,\delta_{f_n(x)}.
\]
If several indices $n$ give the same point $f_n(x)$, their weights are added. The function $p_a(x,y)=\sum_na_n(x)\one_{\{f_n(x)=y\}}$ is Borel on $E$, and $p_a^x$ is a probability vector on $\cls xE$, so $p_a$ is a kernel. If $b=(b_n)_n$ is another such sequence, the triangle inequality in $\ell^1(\cls xE)$ gives
\begin{equation}\label{eq:mixdirac}
\|p_a^x-p_b^x\|_1=\Bigl\|\sum_n\bigl(a_n(x)-b_n(x)\bigr)\delta_{f_n(x)}\Bigr\|_1\le\sum_n|a_n(x)-b_n(x)|.
\end{equation}
Every kernel $p$ is of this form: $p=p_b$ for $b_n(x)=\one_{D_n}(x)\,p(x,f_n(x))$, because $n\mapsto f_n(x)$ is a bijection from $\{n:x\in D_n\}$ onto $\cls xE$. The functions $b_n$ are Borel.

\emph{The family.} Fix a countable Boolean algebra $\cB$ of Borel subsets of $X$ that generates the Borel $\sigma$-algebra, for instance the algebra generated by a countable base of a Polish topology inducing the Borel structure of $X$. Let $S$ be the countable set of finitely supported probability vectors on $\N$ with rational entries. Let $\cP$ be the set of kernels $p_a$ for which there are pairwise disjoint sets $B_1,\dots,B_s\in\cB$ \textup{(}possibly empty\textup{)} with union $X$ and $w^1,\dots,w^s\in S$ with $a(x)=w^i$ for $x\in B_i$. Each $a_n$ is then a Borel simple function, and $\cP$ is countable because $\cB$ and $S$ are.

\emph{Two approximation facts.}
(i) $S$ is dense in the set of probability vectors on $\N$ for the $\ell^1$ norm. Given $v$ and $\eta>0$, choose $N$ with $\sum_{n>N}v_n<\eta$ and rationals $0\le r_n\le v_n$ with $v_n-r_n<\eta/N$ for $2\le n\le N$, and put $r_1=1-\sum_{n=2}^Nr_n$ and $r_n=0$ for $n>N$. Then $r\in S$, $r_1-v_1=\sum_{n=2}^N(v_n-r_n)+\sum_{n>N}v_n\ge0$, and hence $\|r-v\|_1=2\bigl(\sum_{n=2}^N(v_n-r_n)+\sum_{n>N}v_n\bigr)<4\eta$.

(ii) For $\mu\in\Prob(X)$, every Borel set $C\subseteq X$ and every $\eta>0$ there is $A\in\cB$ with $\mu(A\triangle C)<\eta$. Indeed, the Borel sets $C$ with this property form a $\sigma$-algebra containing $\cB$: it is closed under complements because $A^c\triangle C^c=A\triangle C$; and if $C=\bigcup_iC_i$ with each $C_i$ in it, choose $k$ with $\mu(C\setminus\bigcup_{i\le k}C_i)<\eta/2$ and $A_i\in\cB$ with $\mu(A_i\triangle C_i)<\eta/(2k)$, and note that $A=\bigcup_{i\le k}A_i\in\cB$ satisfies $A\triangle C\subseteq(C\setminus\bigcup_{i\le k}C_i)\cup\bigcup_{i\le k}(A_i\triangle C_i)$.

\emph{Approximation.} Let $p=p_b$ be a kernel, $\mu\in\Prob(X)$ and $\eps>0$. Enumerate $S=\{w^1,w^2,\dots\}$. By (i), for each $x$ there is a least $i(x)$ with $\sum_n|b_n(x)-w^{i(x)}_n|<\eps/4$. The sets $C_i=\{x:i(x)=i\}$ are Borel and partition $X$. Choose $s$ with $\mu(C_1\cup\dots\cup C_s)>1-\eps/8$, and by (ii) choose $A_i\in\cB$ with $\mu(A_i\triangle C_i)<\eps/(8s)$ for $i\le s$. Put
\[
B_i=A_i\setminus\textstyle\bigcup_{l<i}A_l\quad(i<s),\qquad B_s=X\setminus\bigcup_{l<s}A_l,
\]
pairwise disjoint members of $\cB$ \textup{(}possibly empty\textup{)} with union $X$; let $a(x)=w^i$ for $x\in B_i$, and $p'=p_a\in\cP$. Let
\[
M=\Bigl(X\setminus\bigcup_{i\le s}C_i\Bigr)\cup\bigcup_{i\le s}(A_i\triangle C_i),\qquad\text{so that}\qquad\mu(M)<\frac\eps8+\frac\eps8=\frac\eps4.
\]
Let $x\notin M$. Then $x\in C_i$ for some $i\le s$, so $x\in A_i$, and $x\notin A_l$ for every $l\le s$ with $l\ne i$, because $x\notin C_l$ and $x\notin A_l\triangle C_l$. Hence $x\in B_i$ and $a(x)=w^i=w^{i(x)}$, and \eqref{eq:mixdirac} gives $\|p'^x-p^x\|_1\le\sum_n|w^{i(x)}_n-b_n(x)|<\eps/4$. For $x\in M$ we use $\|p'^x-p^x\|_1\le2$. Therefore
\[
\int_X\|p'^x-p^x\|_1\,d\mu(x)<\frac\eps4+2\cdot\frac\eps4<\eps.\qedhere
\]
\end{proof}

For $\pi\in\Prob(E)$ we write $\pi_1=(\pr_1)_*\pi$ and $\pi_2=(\pr_2)_*\pi$ for its marginals and $\bar\pi=\frac12(\pi_1+\pi_2)\in\Prob(X)$. For every Borel $g\colon X\to[0,\infty)$,
\begin{equation}\label{eq:marginals}
\int_Eg(x)\,d\pi(x,y)+\int_Eg(y)\,d\pi(x,y)=\int_Xg\,d\pi_1+\int_Xg\,d\pi_2=2\int_Xg\,d\bar\pi.
\end{equation}

\begin{corollary}\label{cor:dense}
Let $\cP=\{p_1,p_2,\dots\}$ be as in Lemma~\ref{lem:dense}, enumerated with repetitions if $\cP$ is finite. For every $\pi\in\Prob(E)$,
\[
\inf_j\int_E\partial p_j\,d\pi=\inf_p\int_E\partial p\,d\pi,
\]
the infimum on the right over all kernels $p$ on $E$.
\end{corollary}

\begin{proof}
The left-hand side is at least the right-hand side because each $p_j$ is a kernel. Conversely, let $p$ be a kernel and $\eta>0$. By Lemma~\ref{lem:dense} there is $j$ with $\int_X\|p_j^x-p^x\|_1\,d\bar\pi(x)<\eta$. For $(x,y)\in E$ the triangle inequality in $\ell^1(\cls xE)$ gives
\[
\partial p_j(x,y)=\|p_j^x-p_j^y\|_1\le\|p_j^x-p^x\|_1+\partial p(x,y)+\|p^y-p_j^y\|_1.
\]
Integrating against $\pi$ and using \eqref{eq:marginals} with $g(x)=\|p_j^x-p^x\|_1$,
\[
\int_E\partial p_j\,d\pi\le\int_E\partial p\,d\pi+2\int_X\|p_j^x-p^x\|_1\,d\bar\pi(x)<\int_E\partial p\,d\pi+2\eta.
\]
As $p$ and $\eta$ were arbitrary, the left-hand side is at most the right-hand side.
\end{proof}

\begin{proof}[Proof of \textup{(2)}$\Rightarrow$\textup{(1)} in Theorem~\ref{thm:main}]
Assume (2). Enumerate the family of Lemma~\ref{lem:dense} as $\cP=\{p_1,p_2,\dots\}$, with repetitions if $\cP$ is finite. Apply Theorem~\ref{thm:minimax} on the standard Borel space $Z=E$ to the Borel functions
\[
d_j=\tfrac12\,\partial p_j\colon E\to[0,1]\qquad(j\in\N).
\]

\emph{The hypothesis of Theorem~\ref{thm:minimax}: $\inf_j\int d_j\,d\pi=0$ for every $\pi\in\Prob(E)$.} Let $\pi\in\Prob(E)$. By (2) there are kernels $q_n$ with $\partial q_n\to0$ $\pi$-almost everywhere. Since $0\le\partial q_n\le2$, the dominated convergence theorem gives $\int\partial q_n\,d\pi\to0$. Hence the right-hand side in Corollary~\ref{cor:dense} vanishes, and so does $\inf_j\int d_j\,d\pi$.

\emph{The family $\cD$.} Let $\cD$ be the set of functions $\delta\colon E\to[0,1]$ with $2\delta\in\cA(E)$. We check the closure hypotheses of Theorem~\ref{thm:minimax}.
\begin{itemize}
\item $d_j\in\cD$: the constant sequence $q_m=p_j$ witnesses $2d_j=\partial p_j\in\cA(E)$.
\item Finite convex combinations: if $\delta_1,\dots,\delta_k\in\cD$ and $\lambda_1,\dots,\lambda_k\ge0$ with $\sum_i\lambda_i=1$, then $2\sum_i\lambda_i\delta_i=\sum_i\lambda_i(2\delta_i)\in\cA(E)$ by Lemma~\ref{lem:elementary}\ref{elem:convex}.
\item Pointwise upper limits: if $\delta_1,\delta_2,\ldots\in\cD$, then $\delta=\limsup_i\delta_i$ takes values in $[0,1]$, and $2\delta=\limsup_i2\delta_i\in\cA(E)$ by Corollary~\ref{cor:limsup}.
\end{itemize}
Theorem~\ref{thm:minimax} gives $0\in\cD$, that is, $0\in\cA(E)$: there are kernels $q_m$ with $\limsup_m\partial q_m\le0$, hence $\partial q_m\to0$, at every pair of $E$. So $E$ is Borel amenable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:known}\ref{known:12}, \ref{known:cfw} and~\ref{known:32} we have (1)$\Rightarrow$(2), (1)$\Rightarrow$(3) and (3)$\Rightarrow$(2). Together with (2)$\Rightarrow$(1), proved above, the three conditions are equivalent.
\end{proof}

\begin{remark}\label{rem:CM}
For measure-hyperfinite $E$ one may replace $\cP$ by uniform kernels on finite subequivalence relations, using a result of Conley and Miller. For Borel equivalence relations $F,F'$ on $X$ and $\mu\in\Prob(X)$ they put
\[
e_\mu(F,F')=\mu\bigl(\{x\in X:\cls xF\ne\cls x{F'}\}\bigr),
\]
a complete pseudometric \cite[Proposition~1.7.3]{CM}, and they prove \cite[Proposition~1.7.4]{CM}: \emph{for every CBER $E$ on $X$ there is a countable family $\{F_1,F_2,\dots\}$ of finite Borel subequivalence relations of $E$ that is $e_\mu$-dense in the set of all finite Borel subequivalence relations of $E$, for every Borel probability measure $\mu$ on $X$.} They use it to prove Segal's theorem \cite{Seg}, \cite[Theorem~1.7.8]{CM}, that the set of $\mu\in\Prob(X)$ for which $E$ is $\mu$-hyperfinite is Borel.

Now let $E$ be measure-hyperfinite and $\pi\in\Prob(E)$. The proof of Proposition~\ref{prop:known}\ref{known:32} provides finite Borel subequivalence relations $\tilde F_k$ of $E$ with $\pi(\tilde F_k)\to1$. If $(x,y)\in\tilde F_k\setminus F_j$, then $y\in\cls x{\tilde F_k}\setminus\cls x{F_j}$; hence $\pi(\tilde F_k\setminus F_j)\le e_{\pi_1}(\tilde F_k,F_j)$, and the $e_{\pi_1}$-density of $\{F_1,F_2,\dots\}$ gives $\inf_j\pi(E\setminus F_j)=0$. By Lemma~\ref{lem:uniform}, the uniform kernels $u_{F_j}$ satisfy $\frac12\partial u_{F_j}=\one_{E\setminus F_j}$. So the functions $d_j=\one_{E\setminus F_j}$ satisfy the hypothesis of Theorem~\ref{thm:minimax}, and the second half of the proof of (2)$\Rightarrow$(1), with $u_{F_j}$ in place of $p_j$, shows that $E$ is Borel amenable.
\end{remark}

\section{Consequences}\label{sec:consequences}

We record consequences of Theorems~\ref{thm:main} and~\ref{thm:frechet} combined with known results. Recall \cite[Definition~3.36]{Kec24} that a \emph{weak Borel reduction} $T\colon E\le_B^wF$ is a countable-to-one Borel map with $x\rel y\Rightarrow T(x)\mathrel{F}T(y)$. For $T\colon E\le^w_BE$ put $x\mathrel{E_t(E,T)}y$ if $T^n(x)\rel T^m(y)$ for some $m,n\ge0$ \cite[\S8.7]{Kec24}. If a countable group $G$ acts on $X$ by Borel automorphisms $x\mapsto g\cdot x$ with $x\rel y\Leftrightarrow g\cdot x\rel g\cdot y$ (an action $a$ by automorphisms of $E$), the \emph{expansion} $E(a)$ is defined by $x\mathrel{E(a)}y$ if $g\cdot x\rel y$ for some $g\in G$ \cite[\S3.10]{Kec24}. A CBER $E$ on $X$ is \emph{measure reducible} to a CBER $F$, $E\le_MF$, if for every Borel probability measure $\mu$ on $X$ there is a Borel set $A$ with $\mu(A)=1$ such that $E|A$ is Borel reducible to $F$ \cite[\S8.11]{Kec24}.

\begin{corollary}\label{cor:consequences}
Let $E$ and $F$ be countable Borel equivalence relations, $E$ on $X$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $E$ is Borel amenable and $T\colon E\le^w_BE$, then $E_t(E,T)$ is Borel amenable. If $E$ is Borel amenable and $a$ is a Borel action of a countable amenable group on $X$ by automorphisms of $E$, then $E(a)$ is Borel amenable.
\item If $E\le_MF$ and $F$ is Borel amenable, then $E$ is Borel amenable.
\item Let $\Gamma$ be a countably infinite group and $Y$ a Polish space, and let $\mathrm{Sh}(\Gamma,Y)$ be the standard Borel space of subshifts of $Y^\Gamma$ considered in \cite[\S5.3]{FKSV}. The set of subshifts whose orbit equivalence relation is Borel amenable is $\boldsymbol\Pi^1_1$. If $\Gamma$ is not amenable, it is $\boldsymbol\Pi^1_1$-complete in $\mathrm{Sh}(\Gamma,\R^\N)$; if $\Gamma$ is residually finite and not amenable, it is $\boldsymbol\Pi^1_1$-complete in $\mathrm{Sh}(\Gamma,[0,1]^\N)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cite[Proposition~9.11(vi),(vii)]{Kec24} (for (vi) see also \cite[2.15]{JKL}), both relations are $2$-amenable. Apply Theorem~\ref{thm:frechet}(a).

(b) By Theorem~\ref{thm:main}, $F$ is measure-hyperfinite. Let $\mu$ be a Borel probability measure on $X$, let $A$ be a Borel set with $\mu(A)=1$ and $f$ a Borel reduction of $E|A$ to $F$, and let $Y$ be the underlying space of $F$. Then $\nu=f_*(\mu|_A)$ is a probability measure on $Y$. Choose a Borel set $B$ with $\nu(B)=1$ such that $F|B$ is hyperfinite. Then $A'=A\cap f^{-1}(B)$ has $\mu(A')=1$, and $f$ is a Borel reduction of $E|A'$ to $F|B$. A Borel reduction between CBERs is countable-to-one, since each of its fibres lies in a single class, so it is a weak Borel reduction, and $E|A'$ is hyperfinite by \cite[Theorem~8.23(i)]{Kec24}. Thus $E$ is measure-hyperfinite, and Theorem~\ref{thm:main} applies.

(c) In the notation of \cite{FKSV}, the set in question is $\mathrm{Sh}_{\mathrm{amen}}(\Gamma,Y)$, defined with the notion of amenability of \cite[\S2.3]{FKSV}, which is Borel amenability. By Theorem~\ref{thm:main} it equals the set $\mathrm{Sh}_{\mathrm{measHyp}}(\Gamma,Y)$ of subshifts whose orbit equivalence relation is measure-hyperfinite, which is $\boldsymbol\Pi^1_1$ by \cite[Proposition~5.25]{FKSV}. The hardness statements are \cite[Proposition~5.25]{FKSV} for $Y=\R^\N$ and \cite[Proposition~5.26]{FKSV} for $Y=[0,1]^\N$.
\end{proof}

In \cite[Proposition~5.25]{FKSV} the set $\mathrm{Sh}_{\mathrm{amen}}(\Gamma,Y)$ is shown to be $\boldsymbol\Sigma^1_2$, and, for non-amenable $\Gamma$, $\boldsymbol\Pi^1_1$-hard in $\mathrm{Sh}(\Gamma,\R^\N)$. As noted in \cite[\S5.3(A)]{FKSV}, every CBER is Borel isomorphic to the orbit equivalence relation of a subshift in $\mathrm{Sh}(\mathbb{F}_\infty,\R^\N)$, where $\mathbb{F}_\infty$ is the free group of countably infinite rank; so (c) applies to a space in which every CBER is represented.

For treeable CBERs see \cite[\S10.5]{Kec24}. Naryshkin and Vaccaro \cite[Corollary~4]{NV} show that a treeable Borel amenable CBER that is Borel bounded in the sense of Boykin and Jackson (see \cite[\S8.4]{Kec24}) is hyperfinite; by Theorem~\ref{thm:main}, the same holds for treeable, Borel bounded, measure-hyperfinite CBERs.

\section{Complements}\label{sec:complements}

This section contains a description of all Borel achievable functions in terms of measures (Theorem~\ref{thm:duality}), of which the equivalence (1)$\Leftrightarrow$(2) of Theorem~\ref{thm:main} is the case $\delta=0$, and a quantitative form of Theorem~\ref{thm:minimax} (Proposition~\ref{prop:identity}).

\subsection{Achievable functions and measures}
For a CBER $E$ and $\pi\in\Prob(E)$ put
\[
\alpha_E(\pi)=\inf\Bigl\{\int_E\partial p\,d\pi:\ p\text{ a kernel on }E\Bigr\}\in[0,2].
\]
If $\alpha_E(\pi)=0$, choose kernels $p_n$ with $\int\partial p_n\,d\pi<2^{-n}$; then $\sum_n\partial p_n<\infty$ $\pi$-almost everywhere, so $\partial p_n\to0$ $\pi$-almost everywhere. Conversely, if $\partial p_n\to0$ $\pi$-almost everywhere, dominated convergence gives $\int\partial p_n\,d\pi\to0$. So condition~(2) of Theorem~\ref{thm:main} says that $\alpha_E$ vanishes identically on $\Prob(E)$. Theorem~\ref{thm:duality} describes the Borel achievable functions in terms of $\alpha_E$.

\begin{theorem}\label{thm:duality}
Let $E$ be a CBER and $\delta\colon E\to[0,2]$ a Borel function. Then $\delta\in\cA(E)$ if and only if
\[
\int_E\delta\,d\pi\ge \alpha_E(\pi)\qquad\text{for every }\pi\in\Prob(E).
\]
\end{theorem}

For $\delta=0$ this is the equivalence (1)$\Leftrightarrow$(2) of Theorem~\ref{thm:main}; in that case $\theta=0$ and $e_\lambda=d_\lambda$ in the proof below, Lemma~\ref{lem:separation} is not needed, and the proof reduces to that of Section~\ref{sec:proof}. The statement has the form of a pointwise bipolar theorem; compare Bartl and Kupper \cite[Theorem~1]{BK} and Proposition~\ref{prop:identity} below, which computes the least constant bound for members of the smallest family $\cD_0$. Besides Theorem~\ref{thm:minimax}, the proof uses the following separation lemma for a single measure.

\begin{lemma}\label{lem:separation}
Let $Z$ be a standard Borel space, $\pi\in\Prob(Z)$, and let $\theta,d_1,d_2,\ldots\colon Z\to[0,1]$ be Borel functions such that $\inf_j\int(d_j-\theta)\,d\nu\le0$ for every $\nu\in\Prob(Z)$ with $\nu\ll\pi$. Then for every $\eps>0$ there are $k\in\N$ and a probability vector $(\lambda_1,\dots,\lambda_k)$ with
\[
\int_Z\Bigl(\sum_{j\le k}\lambda_jd_j-\theta\Bigr)^+d\pi<\eps.
\]
\end{lemma}

\begin{proof}
Suppose that the conclusion fails for some $\eps>0$. We work in the real Hilbert space $L^2(\pi)$. Let $C$ be the set of finite convex combinations of the functions $d_j-\theta$, and let
\[
\Gamma=\{h+g:\ h\in C,\ g\in L^2(\pi),\ g\ge0\ \pi\text{-almost everywhere}\},
\]
a nonempty convex set. For $h\in C$ and $g\ge0$ $\pi$-almost everywhere we have $|h+g|\ge h^+$ $\pi$-almost everywhere, so by the Cauchy--Schwarz inequality
\[
\|h+g\|_2\ge\|h^+\|_2\ge\int h^+\,d\pi\ge\eps.
\]
Hence the closure $\overline\Gamma$ is a closed convex set all of whose elements have norm at least $\eps$. Let $\rho=\inf\{\|\gamma\|_2:\gamma\in\overline\Gamma\}\ge\eps$ and choose $\gamma_n\in\overline\Gamma$ with $\|\gamma_n\|_2\to\rho$. Since $\frac12(\gamma_n+\gamma_m)\in\overline\Gamma$, the parallelogram law gives $\bigl\|\frac12(\gamma_n-\gamma_m)\bigr\|_2^2=\frac12\|\gamma_n\|_2^2+\frac12\|\gamma_m\|_2^2-\bigl\|\frac12(\gamma_n+\gamma_m)\bigr\|_2^2\le\frac12\|\gamma_n\|_2^2+\frac12\|\gamma_m\|_2^2-\rho^2\to0$, so $(\gamma_n)$ is a Cauchy sequence; its limit $\varphi\in\overline\Gamma$ satisfies $\|\varphi\|_2=\rho$. For $\gamma\in\overline\Gamma$ and $0<t\le1$ the point $\varphi+t(\gamma-\varphi)$ lies in $\overline\Gamma$, so $2t\langle\varphi,\gamma-\varphi\rangle+t^2\|\gamma-\varphi\|_2^2\ge0$; dividing by $t$ and letting $t\to0$ gives
\begin{equation}\label{eq:separation}
\langle\varphi,\gamma\rangle\ge\|\varphi\|_2^2\ge\eps^2\qquad(\gamma\in\overline\Gamma).
\end{equation}
If $\gamma\in\Gamma$, $B\subseteq Z$ is Borel and $s>0$, then $\gamma+s\one_B\in\Gamma$, and \eqref{eq:separation} gives $\langle\varphi,\gamma\rangle+s\int_B\varphi\,d\pi\ge\eps^2$. Letting $s\to\infty$ shows $\int_B\varphi\,d\pi\ge0$ for every Borel $B$, so $\varphi\ge0$ $\pi$-almost everywhere. Since $\varphi\ne0$ and $\pi$ is a probability, $c=\int\varphi\,d\pi$ is finite and positive, and $\nu=c^{-1}\varphi\,\pi$ belongs to $\Prob(Z)$ and satisfies $\nu\ll\pi$. Each $d_j-\theta$ lies in $C\subseteq\Gamma$, so by \eqref{eq:separation}
\[
\int(d_j-\theta)\,d\nu=c^{-1}\langle\varphi,d_j-\theta\rangle\ge c^{-1}\eps^2\qquad\text{for every }j,
\]
contrary to the hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:duality}]
Suppose $\delta\in\cA(E)$, witnessed by kernels $q_m$, and let $\pi\in\Prob(E)$. The functions $\partial q_m$ are Borel with values in $[0,2]$, so Fatou's lemma applied to $2-\partial q_m$ gives
\[
\int\delta\,d\pi\ge\int\limsup_m\partial q_m\,d\pi\ge\limsup_m\int\partial q_m\,d\pi\ge \alpha_E(\pi).
\]

Conversely, suppose that $\int\delta\,d\pi\ge \alpha_E(\pi)$ for every $\pi\in\Prob(E)$. Let $\cP=\{p_1,p_2,\dots\}$ be a countable family of kernels as in Lemma~\ref{lem:dense}, enumerated with repetitions if it is finite.

\emph{Step 1.} By Corollary~\ref{cor:dense}, $\inf_j\int\partial p_j\,d\pi=\alpha_E(\pi)$ for every $\pi\in\Prob(E)$.

\emph{Step 2: a countable family of functions whose integrals have infimum $0$ for every measure.} Put $\theta=\delta/2$ and $d_j=\partial p_j/2$, Borel functions $E\to[0,1]$. By Step~1 and the hypothesis, $\inf_j\int(d_j-\theta)\,d\nu=\frac12\bigl(\alpha_E(\nu)-\int\delta\,d\nu\bigr)\le0$ for every $\nu\in\Prob(E)$. Let $S$ be the countable set of finitely supported probability vectors on $\N$ with rational entries, as in the proof of Lemma~\ref{lem:dense}, and for $\lambda\in S$ put
\[
d_\lambda=\sum_j\lambda_jd_j,\qquad e_\lambda=(d_\lambda-\theta)^+,
\]
Borel functions $E\to[0,1]$. Let $\pi\in\Prob(E)$ and $\eps>0$. Lemma~\ref{lem:separation} (with $Z=E$) gives a probability vector $(\lambda_1,\dots,\lambda_k)$ with $\int(\sum_{j\le k}\lambda_jd_j-\theta)^+d\pi<\eps$. Choose $\lambda'\in S$ supported in $\{1,\dots,k\}$ with $\sum_{j\le k}|\lambda_j-\lambda'_j|<\eps$; this is possible by fact~(i) in the proof of Lemma~\ref{lem:dense}, applied with $N=k$. Since $|(u-\theta)^+-(v-\theta)^+|\le|u-v|$ for real $u,v$ and $0\le d_j\le1$, we get $\int e_{\lambda'}\,d\pi<2\eps$. Hence $\inf_{\lambda\in S}\int e_\lambda\,d\pi=0$ for every $\pi\in\Prob(E)$.

\emph{Step 3: transfer to kernels.} Let $\cD$ be the family of functions $e\colon E\to[0,1]$ such that $\min(\delta+2e,2)\in\cA(E)$.
\begin{itemize}
\item Each $e_\lambda$ belongs to $\cD$: $\delta+2e_\lambda=2\max(\theta,d_\lambda)\ge2d_\lambda=\sum_j\lambda_j\,\partial p_j$, which lies in $\cA(E)$ by Lemma~\ref{lem:elementary}\ref{elem:convex}, because $\partial p_j\in\cA(E)$. As $2d_\lambda\le2$, also $\min(\delta+2e_\lambda,2)\ge2d_\lambda$, and Lemma~\ref{lem:elementary}\ref{elem:up} applies.
\item $\cD$ is closed under finite convex combinations: if $e=\sum_i\mu_ie_i$ with $e_i\in\cD$, then, since $t\mapsto\min(t,2)$ is concave, $\min(\delta+2e,2)\ge\sum_i\mu_i\min(\delta+2e_i,2)$, and Lemma~\ref{lem:elementary}\ref{elem:convex} and~\ref{elem:up} apply.
\item $\cD$ is closed under pointwise upper limits of sequences: if $e=\limsup_ie_i$ with $e_i\in\cD$, then, since $t\mapsto\min(\delta(x,y)+2t,2)$ is continuous and nondecreasing, $\min(\delta+2e,2)=\limsup_i\min(\delta+2e_i,2)$, which lies in $\cA(E)$ by Corollary~\ref{cor:limsup}.
\end{itemize}
By Step~2, Theorem~\ref{thm:minimax} applies to $Z=E$, the functions $e_\lambda$, $\lambda\in S$ (enumerated as a sequence), and the family $\cD$. So $0\in\cD$, that is, $\delta=\min(\delta,2)\in\cA(E)$.
\end{proof}

\subsection{A quantitative form of Theorem~\ref{thm:minimax}}

For constant functions in place of $\delta$ there is the following quantitative form of Theorem~\ref{thm:minimax}, in which no hypothesis on the functions $d_j$ is made. It is the analogue of the finite minimax identity, with finite convex combinations of the $d_j$ replaced by the smallest family closed under finite convex combinations and upper limits of sequences.

\begin{proposition}\label{prop:identity}
Let $Z$ be a nonempty standard Borel space and $d_1,d_2,\ldots\colon Z\to[0,1]$ Borel functions. Let $\cD_0$ be the smallest family of functions $Z\to[0,1]$ that contains every $d_j$ and is closed under finite convex combinations and under pointwise upper limits of sequences \textup{(}the intersection of all such families; the family of all functions $Z\to[0,1]$ is one of them\textup{)}. Then
\begin{equation}\label{eq:identity}
\min_{\delta\in\cD_0}\ \sup_{z\in Z}\delta(z)\;=\;\sup_{\mu\in\Prob(Z)}\ \inf_j\int d_j\,d\mu .
\end{equation}
In particular, if $0\in\cD_0$, then $\inf_j\int d_j\,d\mu=0$ for every $\mu\in\Prob(Z)$.
\end{proposition}

\begin{proof}
Put $\sigma=\sup_{\mu\in\Prob(Z)}\inf_j\int d_j\,d\mu$. The Borel functions $f\colon Z\to[0,1]$ satisfying $\int f\,d\mu\ge\inf_j\int d_j\,d\mu$ for every probability $\mu$ form a family containing the generators and closed under finite convex combinations. Fatou's lemma applied to $1-f_n$ gives closure under pointwise upper limits. By minimality, every $f\in\cD_0$ is therefore Borel and satisfies $\sup_Z f\ge\sigma$.

Since $\sigma\in[0,1]$ satisfies \eqref{eq:minimax-bound}, the quantitative bound in Section~\ref{sec:minimax} supplies $\delta\in\cD_0$ with $\delta\le\sigma$ everywhere. Thus $\sup_Z\delta=\sigma$, giving the claimed minimum. If $0\in\cD_0$, then $\sigma=0$ and every integral infimum is zero.
\end{proof}

\begin{remark}
The kernels produced in the proof of Theorem~\ref{thm:main} come with no rate of convergence of the defects, and the proof does not produce finite subequivalence relations exhausting $E$. Whether the conditions of Theorem~\ref{thm:main} imply hyperfiniteness is not addressed here; see \cite[Problems~8.29 and~9.5]{Kec24}.
\end{remark}


\begin{thebibliography}{FKSV26}

\bibitem[ADR00]{ADR}
C.~Anantharaman-Delaroche and J.~Renault, \emph{Amenable groupoids}, Monographies de L'Enseignement Math\'ematique \textbf{36}, L'Enseignement Math\'ematique, Geneva, 2000.

\bibitem[BK19]{BK}
D.~Bartl and M.~Kupper, \emph{A pointwise bipolar theorem}, Proc. Amer. Math. Soc. \textbf{147} (2019), no.~4, 1483--1495. \href{https://doi.org/10.1090/proc/14231}{doi:10.1090/proc/14231}.

\bibitem[BO08]{BO}
N.~P.~Brown and N.~Ozawa, \emph{$C^*$-algebras and finite-dimensional approximations}, Graduate Studies in Mathematics \textbf{88}, American Mathematical Society, Providence, RI, 2008.

\bibitem[CFW81]{CFW}
A.~Connes, J.~Feldman and B.~Weiss, \emph{An amenable equivalence relation is generated by a single transformation}, Ergodic Theory Dynam. Systems \textbf{1} (1981), no.~4, 431--450. \href{https://doi.org/10.1017/S014338570000136X}{doi:10.1017/S014338570000136X}.

\bibitem[CM17]{CM}
C.~T.~Conley and B.~D.~Miller, \emph{Measure reducibility of countable Borel equivalence relations}, Ann. of Math. (2) \textbf{185} (2017), no.~2, 347--402. \href{https://doi.org/10.4007/annals.2017.185.2.1}{doi:10.4007/annals.2017.185.2.1}.

\bibitem[ET24]{ET}
G.~Elek and \'A.~Tim\'ar, \emph{Uniform Borel Amenability}, preprint, 2024, \href{https://arxiv.org/abs/2408.12565}{arXiv:2408.12565}.

\bibitem[FKSV26]{FKSV}
J.~Frisch, A.~S.~Kechris, F.~Shinko and Z.~Vidny\'anszky, \emph{Realizations of countable Borel equivalence relations}, Mem. Amer. Math. Soc. \textbf{320} (2026), no.~1632. Numbering as in \href{https://arxiv.org/abs/2109.12486v10}{arXiv:2109.12486v10}.

\bibitem[JKL02]{JKL}
S.~Jackson, A.~S.~Kechris and A.~Louveau, \emph{Countable Borel equivalence relations}, J. Math. Log. \textbf{2} (2002), no.~1, 1--80. \href{https://doi.org/10.1142/S0219061302000138}{doi:10.1142/S0219061302000138}.

\bibitem[Kec93]{Kec93}
A.~S.~Kechris, \emph{Amenable versus hyperfinite Borel equivalence relations}, J. Symbolic Logic \textbf{58} (1993), no.~3, 894--907. \href{https://doi.org/10.2307/2275102}{doi:10.2307/2275102}.

\bibitem[Kec95]{Kec95}
A.~S.~Kechris, \emph{Classical descriptive set theory}, Graduate Texts in Mathematics \textbf{156}, Springer-Verlag, New York, 1995.

\bibitem[Kec25]{Kec24}
A.~S.~Kechris, \emph{The theory of countable Borel equivalence relations}, Cambridge Tracts in Mathematics \textbf{234}, Cambridge University Press, Cambridge, 2025. \href{https://doi.org/10.1017/9781009562256}{doi:10.1017/9781009562256}. References are to the numbering of the pre-publication version of 5 March 2024, \url{https://www.pma.caltech.edu/documents/7948/CBER.pdf}; in the printed edition the chapter numbers are lower by one.

\bibitem[KM04]{KM}
A.~S.~Kechris and B.~D.~Miller, \emph{Topics in orbit equivalence}, Lecture Notes in Mathematics \textbf{1852}, Springer-Verlag, Berlin, 2004. \href{https://doi.org/10.1007/b99421}{doi:10.1007/b99421}.

\bibitem[Kra26]{Kranz}
J.~Kranz, \emph{Topological and measurewise amenability for locally compact groupoids}, preprint, 2026, \href{https://arxiv.org/abs/2611.10010}{arXiv:2611.10010}.

\bibitem[Mar17]{Marks}
A.~S.~Marks, \emph{A short proof of the Connes--Feldman--Weiss theorem}, preprint, 2017 (revised 2023), \url{https://math.berkeley.edu/~marks/notes/cfw.pdf}.

\bibitem[NV26]{NV}
P.~Naryshkin and A.~Vaccaro, \emph{Hyper-u-amenability and hyperfiniteness of treeable equivalence relations}, Forum Math. Sigma \textbf{14} (2026), e29. \href{https://doi.org/10.1017/fms.2026.10171}{doi:10.1017/fms.2026.10171}.

\bibitem[Ren15]{Ren}
J.~Renault, \emph{Topological amenability is a Borel property}, Math. Scand. \textbf{117} (2015), no.~1, 5--30. \href{https://doi.org/10.7146/math.scand.a-22235}{doi:10.7146/math.scand.a-22235}. Numbering as in \href{https://arxiv.org/abs/1302.0636}{arXiv:1302.0636v2}.

\bibitem[Seg97]{Seg}
M.~Segal, \emph{Hyperfiniteness}, Ph.D. thesis, Hebrew University of Jerusalem, 1997.

\bibitem[TTD26]{TTD}
A.~Tserunyan and R.~Tucker-Drob, \emph{Amenable subrelations of treeable equivalence relations and applications to anti-treeability}, preprint, 2026, \href{https://arxiv.org/abs/2610.32038}{arXiv:2610.32038}.

\end{thebibliography}
\end{document}